\pdfoutput=1
\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=6pt]{caption}
\usepackage{array}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,urlcolor=blue!55!black,citecolor=blue!55!black,linkcolor=blue!55!black]{hyperref}
\definecolor{pqInk}{RGB}{32,53,78}
\definecolor{pqBlue}{RGB}{192,224,244}
\definecolor{pqTeal}{RGB}{32,118,111}
\definecolor{pqAmber}{RGB}{149,67,17}
\hypersetup{
  pdftitle={Peaceable Queens on Odd Squares},
  pdfauthor={Jason Davies},
  pdfsubject={Extremal combinatorics and computer-assisted proof}
}

\setlist{itemsep=2pt,parsep=0pt,topsep=5pt}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb{R}}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\EE}{\mathbb{E}}

\newcommand{\fl}[1]{\lfloor #1 \rfloor}
\newcommand{\ce}[1]{\lceil #1 \rceil}

\title{\textbf{Peaceable Queens on Odd Squares}}
\author{Jason Davies\thanks{\href{mailto:jason@jasondavies.com}{\texttt{jason@jasondavies.com}}}}
\date{16 December 2026}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE \@title\par}\vspace{.65em}
    \ifx\@author\@empty\else{\large\@author\par}\medskip\fi
    {\large \@date\par}
  \end{center}\vspace{.4em}}
\makeatother

\def\oddRootI{-0.167275}
\def\oddRootJ{0.475617}
\def\oddRootK{1.568954}
\def\oddAdvantage{%
  (-1.19,-0.394491)
  (-1,-0.354095)
  (0,0.071129)
  (1,-0.078422)
  (2.37,0.110413)
}
\def\oddCeiling{0.621262}
\def\oddCentre{0.621259}
\def\oddLossPoints{%
  (-60,42.1317)
  (-59,43.8961)
  (-58,45.6604)
  (-57,47.3719)
  (-56,24.2058)
  (-55,25.8643)
  (-54,27.6816)
  (-53,29.4990)
  (-52,31.1575)
  (-51,32.9748)
  (-50,34.7392)
  (-49,36.4507)
  (-48,38.1621)
  (-47,30.2931)
  (-46,32.0575)
  (-45,33.7689)
  (-44,35.5333)
  (-43,37.4036)
  (-42,39.1150)
  (-41,40.8265)
  (-40,42.6438)
  (-39,31.7048)
  (-38,31.8283)
  (-37,33.6456)
  (-36,35.4100)
  (-35,37.2802)
  (-34,34.9160)
  (-33,36.7333)
  (-32,38.5507)
  (-31,40.2621)
  (-30,38.9036)
  (-29,20.0778)
  (-28,21.8422)
  (-27,23.6595)
  (-26,25.4239)
  (-25,23.1655)
  (-24,24.9829)
  (-23,26.8002)
  (-22,28.5646)
  (-21,30.3819)
  (-20,23.6244)
  (-19,25.3888)
  (-18,27.2061)
  (-17,28.9705)
  (-16,26.7651)
  (-15,28.5295)
  (-14,30.3468)
  (-13,32.0582)
  (-12,33.7697)
  (-11,35.6400)
  (-10,37.2985)
  (-9,8.2570)
  (-8,9.9685)
  (-7,11.8387)
  (-6,13.5502)
  (-5,15.3146)
  (-4,17.1848)
  (-3,18.8434)
  (-2,20.5019)
  (-1,22.2663)
  (0,0.0000)
  (1,1.9232)
  (2,3.6346)
  (3,5.3990)
  (4,7.1634)
  (5,8.8749)
  (6,10.7451)
  (7,12.5095)
  (8,14.2739)
  (9,15.9854)
  (10,9.1750)
  (11,10.9393)
  (12,12.6508)
  (13,14.4681)
  (14,16.1796)
  (15,18.0498)
  (16,19.7613)
  (17,21.4728)
  (18,23.1842)
  (19,25.1074)
  (20,26.8718)
  (21,23.9253)
  (22,25.6897)
  (23,27.4012)
  (24,29.2185)
  (25,31.0358)
  (26,23.5902)
  (27,25.3546)
  (28,27.1190)
  (29,28.8834)
  (30,19.4264)
  (31,21.1908)
  (32,22.9552)
  (33,24.7725)
  (34,26.5369)
  (35,28.3013)
  (36,30.0657)
  (37,31.8301)
  (38,33.5415)
  (39,30.3833)
  (40,32.1477)
  (41,33.9121)
  (42,35.7294)
  (43,37.4938)
  (44,39.3112)
  (45,41.0226)
  (46,42.7870)
  (47,44.6043)
  (48,30.7541)
  (49,32.4655)
  (50,34.2299)
  (51,36.1002)
  (52,37.8116)
  (53,39.6819)
  (54,41.3404)
  (55,43.0519)
  (56,44.7633)
  (57,23.7145)
  (58,25.4789)
  (59,27.2432)
  (60,29.0606)
}
\def\oddPeakPoints{%
  (-4,0.322155)
  (-3,-0.103069)
  (-2,0.471707)
  (-1,0.046483)
  (0,0.621259)
  (1,0.196035)
  (2,-0.229189)
  (3,0.345587)
  (4,-0.079638)
}
\begin{document}
\maketitle

\begin{abstract}
Let $a(n)$ be the largest common size of two armies of queens on an
$n\times n$ board with no attacks between colours. For odd $n$ we prove
\[
 a(n)=\frac7{48}n^2-c_*n+b_*\sqrt n+O(n^{1/7}),
 \qquad c_*=0.00623132\ldots,\quad b_*=-0.00796968\ldots .
\]
On an odd board the switches between white and black lines cannot balance to
first order. Moving the switches by order $\sqrt n$ reduces the linear
shortfall. The largest root $t_*$ of a sextic determines both coefficients,
with $c_*=1/(24t_*)$.

In each odd class modulo twelve the exponent $1/7$ is sharp. The remainder has
upper limit $\mathcal C=0.62126165\ldots$ and its closest approach on $[N,2N]$
is $N^{-1/5+o(1)}$. For odd $n\ge4\cdot10^{28}$ with remainder at least
$\mathcal C-1/32$ there are exactly $16$ labelled optimal placements. The
normalised remainder has distinct subsequential distributions on dyadic
intervals, while suitably scaled increments obey a two-point law.

For odd $n\ge10^{168}$ an integer program in nine cuts and four parity offsets
gives the exact optimum. Lattice searches in dimensions six and three find it
and a compact optimal placement in time polynomial in $\log n$. With one army
of size $a(n)$, the other has at most $a(n)+2$ queens, as conjectured by
Kamenetsky. Equality occurs infinitely often in every odd class modulo twelve.
\end{abstract}

\subsection*{Verification and scope}
This computer-assisted proof has a partial Lean~4.37.0 formalisation. The
written proof derives switch localisation directly from finite stability in
Paper~I~\cite{Density} and supplies the geometric reductions, lattice
arguments, bit complexity and limit theorems. Only the lower bound on closest
approach uses Schmidt's Subspace Theorem.

External Python programs verify the finite comparisons, including a central
estimate on $277$ intervals, using integers, rationals and outward rational
intervals. Lean takes the relevant inequalities as explicit hypotheses and
checks algebraic deductions and threshold arithmetic. There is no end-to-end
Lean proof. Section~\ref{sec:verification} details the checks and AI use.

\section{The odd squares}\label{sec:results}

Two armies of queens on an ordinary board are \emph{peaceable} if no queen
attacks one of the other colour. Let $a(n)$ be the largest possible size of
the smaller army on an $n\times n$ board. With one army of size $a(n)$, let
$b(n)$ be the largest size of the other. These sequences are OEIS~A250000 and
A308632~\cite{OEIS_A250000,OEIS_A308632}. Their difference $b(n)-a(n)$ is the
\emph{aggressor gap}. We count optimal placements with exactly $a(n)$ queens
of each colour, treating cells and colours as labelled.

Ainley's construction~\cite[Fig.~28(A)]{Ainley1977} occupies a fraction
$\alpha=7/48$ of the square in each colour. For even $n\ge19\,800\,000\,000$,
Paper~II~\cite{Even} gives $a(n)=\fl{\alpha n^2}$. On odd boards
$a(49)=349<350$~\cite{Davies2026Shortfall} already rules out this formula. We
show that the shortfall grows linearly.

\subsection{The main terms and the remainder}
Let $t_*=6.68664678\ldots$ be the largest root of
\begin{equation}\label{eq:sextic}
 P(t)=t^6+134t^5-1101t^4+556t^3+3703t^2-1698t-27.
\end{equation}
Then $c_*=1/(24t_*)$. Write $\beta=-b_*>0$ for the square-root loss
coefficient and $\mathcal C$ for the limiting peak height.
Equations~\eqref{eq:constants} and~\eqref{eq:height} give their algebraic
definitions. With $X=\sqrt n$, define the three-term approximation $T$, its
signed error $E$ and the deficit $D$ from the peak by
\begin{equation}\label{eq:targets}
 T(n)=\alpha n^2-c_*n+b_*X,\qquad E(n)=T(n)-a(n),\qquad
 D(n)=E(n)+\mathcal C .
\end{equation}

\begin{theorem}[Sharp remainder]\label{thm:main}
For odd $n$ we have $a(n)=T(n)+O(n^{1/7})$. If $n\ge10^{168}$, then
$E(n)\le10^{49}n^{1/7}$ and at least five of $m=n,n+2,\ldots,n+10$ satisfy
$E(m)>5\cdot10^{-19}n^{1/7}$. For each odd $r\bmod12$ and a sufficiently large
absolute constant $H_0$, uniformly in $H_0\le H\le N^{1/7}$,
\begin{equation}\label{eq:frequency}
 \#\{N\le n\le 2N:n\equiv r\bmod12,\ E(n)\le H\}
   \asymp \sqrt N\,H^{7/2}.
\end{equation}
In particular $E(n)/n^{1/7}$ has lower limit zero and positive finite
upper limit in each class.
\end{theorem}

\begin{theorem}[Peaks]\label{thm:peaks}
With $n$ restricted to any fixed odd class modulo twelve,
\[
 \limsup (a(n)-T(n))=\mathcal C=0.621261654485482829522997\ldots,
 \qquad
 \min_{N\le n\le 2N}D(n)=N^{-1/5+o(1)}.
\]
For every odd $n\ge4\cdot10^{28}$ we have $D(n)\ge-5/\sqrt n$. If also
$D(n)\le1/32$, there are exactly $16$ labelled optimal placements. They form a
single orbit under board symmetries and colour exchange. Both armies are
saturated, so neither admits an additional queen.
\end{theorem}

An elementary lattice count gives the upper bound on the minimum. Schmidt's
Subspace Theorem gives the lower bound, ineffectively. At scale $n^{1/7}$ even
the frequency of a fixed event can oscillate.

\begin{theorem}[Oscillating frequencies]\label{thm:oscillation}
Let $P_j$ be the proportion of odd $n\in[2^j,2^{j+1})$ with
$D(n)/n^{1/7}\le1/64$. Then
\[
 \limsup_{j\to\infty} P_j=0.0282378638641522\ldots,\qquad
 \liminf_{j\to\infty} P_j<0.0282.
\]
Both assertions hold in each odd class modulo twelve and with $E$ in place of
$D$. The event has no natural density. The normalised errors have a limiting
distribution under logarithmic averaging with weights $1/n$.
\end{theorem}

For $n$ uniform in any odd class on $[N,2N)$, the increment of
$a(n)-\alpha n^2$ from $n$ to $n+12j$, divided by $j$, has a two-point limit
law when $N^{1/28}=o(j)$ and $j=o(N^{1/7})$
(Proposition~\ref{prop:increments}).

\subsection{Exact computation and the aggressor gap}
\begin{theorem}[Computation and surplus]\label{thm:solver}
For odd $n\ge10^{168}$, an integer program in nine cuts and four
parity offsets gives $a(n)$ exactly. One can compute the value and
a compact optimal placement in time polynomial in $\log n$.
Every optimal placement meets every row and column and
$b(n)-a(n)\le2$. In each odd residue modulo twelve all three gaps
$0,1,2$ occur infinitely often.
\end{theorem}

Together with the even result~\cite{Even}, this proves the eventual form of
Kamenetsky's conjecture~\cite[comment of 14 October 2019]{OEIS_A308632}. A
size test can certify individual sides below the uniform threshold. For example,
\[
 a(10^{30}+1)=145833333333333333333333333333618768675388983831390752694998 .
\]
Table~\ref{tab:answers} also records the search at $10^{210}+1$.

\subsection{Why the exponents appear}
Every occupied row, column or diagonal is monochromatic. Near the optimum,
colour changes lie in eight short windows. Pack each window to a single cut
preserving the number of white lines. The two counts have opposite linear
terms $\pm ng/12$, where the imbalance $g$ is an integer minus $7n/2$. Oddness
excludes $g=0$. The quadratic terms can offset a loss of order $n$ only once
the cuts move distances of order $\sqrt n$.

Index the diagonals by the sum or difference of the row and column indices. At
the centre the middle difference cut splits into three
(Figure~\ref{fig:switches}). Here $v$ measures difference from the
intersection of the central row and column cuts, and $e$ measures how far the
sum coordinate there exceeds the sum cut. The zeros $I,J,K$ separate the
preferred colours.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\footnotesize,text=pqInk,>=Stealth,
  rule/.style={draw=pqInk,line width=.45pt},
  head/.style={font=\footnotesize\bfseries,anchor=west,inner sep=0pt},
  grid/.style={draw=pqInk!24,line width=.3pt}]
  \node[head] at (0,5.33) {A\quad The missing balanced cut};
  \node[head] at (8.04,5.33) {B\quad Splitting the middle switch};
  \draw[pqInk!30] (7.47,.04)--(7.47,5.48);
  \begin{scope}[shift={(3.72,1.36)},x=1.4cm,y=.93cm]
    \node at (0,3.56) {Linear loss in units of $n/24$};
    \foreach \v in {0,1,2,3}{
      \draw[grid] (-2.04,\v)--(2.04,\v);
      \node[left] at (-2.04,\v) {$\v$};
    }
    \draw[rule,->] (-2.08,0)--(2.2,0) node[right] {$g$};
    \draw[pqInk!62] (-1.6,3.2)--(0,0)--(1.6,3.2);
    \foreach \x in {-1,0,1}{
      \draw[pqTeal,fill=white,line width=.9pt] (\x,{2*abs(\x)}) circle[radius=2.05pt];
      \node[below] at (\x,-.04) {$\x$};
    }
    \foreach \x/\s in {-1.5/{-\tfrac32},-.5/{-\tfrac12},.5/{\tfrac12},1.5/{\tfrac32}}{
      \draw[pqAmber,densely dotted] (\x,0)--(\x,{2*abs(\x)});
      \fill[pqAmber] (\x,{2*abs(\x)}) circle[radius=2.15pt];
      \node[below,pqAmber] at (\x,-.04) {$\s$};
    }
    \draw[pqTeal,fill=white,line width=.9pt] (-1.31,-1.08) circle[radius=2.05pt];
    \node[right] at (-1.2,-1.08) {even $n$};
    \fill[pqAmber] (.33,-1.08) circle[radius=2.15pt];
    \node[right] at (.44,-1.08) {odd $n$};
  \end{scope}
  \begin{scope}[shift={(10.64,3.47)},x=1.69cm,y=6.27cm]
    \node at (.70,.189) {White advantage divided by $e$};
    \foreach \x in {-1,0,1,2}
      \draw[grid] (\x,-.39)--(\x,.115);
    \draw[rule,->] (-1.23,0)--(2.47,0) node[right] {$v/e$};
    \draw[rule] (0,-.39)--(0,.115);
    \foreach \x/\lab in {\oddRootI/I,\oddRootJ/J,\oddRootK/K}{
      \draw[pqAmber,densely dotted] (\x,0)--(\x,-.465);
      \fill[pqAmber] (\x,0) circle[radius=1.7pt];
      \node[above,pqAmber] at (\x,.045) {$\lab$};
    }
    \draw[pqTeal,line width=1pt] plot coordinates {\oddAdvantage};
    \foreach \x in {-1,0,1,2}
      \node[below,fill=white,inner sep=1pt] at (\x,-.013) {$\x$};
    \foreach \l/\r/\bg/\ink/\lab in {-1.19/\oddRootI/pqInk/white/B,
      \oddRootI/\oddRootJ/pqBlue/pqInk/W,\oddRootJ/\oddRootK/pqInk/white/B,
      \oddRootK/2.37/pqBlue/pqInk/W}{
      \fill[\bg] (\l,-.48) rectangle (\r,-.397);
      \node[text=\ink] at ({(\l+\r)/2},-.4385) {\lab};
    }
    \draw[rule] (-1.19,-.48) rectangle (2.37,-.397);
  \end{scope}
\end{tikzpicture}
\caption{Why an odd side costs a linear term. A shows the loss $n|g|/12$
before quadratic terms are included. In B the three zeros of the limiting
comparison~\eqref{eq:central-comparison} determine the preferred difference
colour. The bar reads black, white, black, white in increasing order
of the diagonal index. The middle interval of black is essential.}
\label{fig:switches}
\end{figure}

Section~\ref{sec:switches} derives the windows from finite stability, allowing
arbitrarily many changes inside them. A weighted count, with the central
contribution bounded on $172+105=277$ parameter intervals, forces the
displacements close to a ray determined by $t_*$
(Sections~\ref{sec:central}--\ref{sec:inverse}). Of the resulting ten cuts,
nine are free once $g=1/2$ (Section~\ref{sec:program}).

A loss of order $H$ allows motion of order $\sqrt H$ across the ray but only
$H/\sqrt n$ in one linear form. Its coefficients span the sextic field. On
integer moves of size $O(\sqrt H)$ distinct values are separated by at least a
constant times $H^{-5/2}$. Equating the two scales gives $H=n^{1/7}$
(Section~\ref{sec:spacing}). The same projection onto six coordinates drives
the algorithm in Section~\ref{sec:solver}. At a peak, exact balance selects
one side per projected point. The five transverse directions give the exponent
$1/5$ (Section~\ref{sec:peaks}). At the seventh-root scale the shape of the
projected lattice governs the frequencies (Section~\ref{sec:law}).

\paragraph{Earlier work.}
Bosch~\cite{Bosch1999} gave an integer programming formulation. Jubin
rediscovered the construction~\cite{OEIS_A250000}. Yao and
Zeilberger~\cite{YaoZeilberger2022} studied pentagonal regions, and Clinch,
Drescher, Huynh and Saffidine~\cite{CDHS2025} gave bounds and algorithms for
ordinary and toroidal boards. The density $7/48$ was established in
Paper~I~\cite{Density} and independently by Nazarov~\cite{Nazarov2026}. Only
Section~\ref{sec:switches} uses stability from Paper~I, whose certificates are
archived separately~\cite{DensityCode}.

\section{An identity for irregular switches}\label{sec:switches}

Index columns and rows by $0\le x,y<n$, with centres $x+\tfrac12,y+\tfrac12$.
Call rows and columns \emph{axes}, and each family of parallel diagonals a
\emph{pencil}. An occupied line is monochromatic, since successive queens of
opposite colours would attack. A \emph{completion} assigns each line a bit
(one for white) consistent with its occupants. All cells whose four bits agree
can be filled simultaneously. Thus $a(n)=\max\min(W,B)$ over completions,
where $W,B$ count white and black \emph{agreements}.

\subsection{Eight windows}
A \emph{switch word} $f\colon\ZZ\to\{0,1\}$ is eventually one on the left and
zero on the right. Between these tails it may change in either direction. If
line $i$ has centre $i+o$, a change between $k-1$ and $k$ lies at
$\bar k=k+o-1/2$. Require every change to lie within $n/46$ of its anchor in
Table~\ref{tab:windows}, or $n/30$ for $M$. The four white indicators are
\begin{equation}\label{eq:words}
 H(y),\qquad A(x)-B_1(x)+C(x),\qquad S(x+y),\qquad
 L(y-x)-M(y-x)+R(y-x).
\end{equation}
Within each family the windows are disjoint. The reference pattern places the
cuts at their anchors. With $\rho=y-x$, its white tests are
\[
 y+\tfrac12<n/2,\quad x+\tfrac12\in[0,n/4)\cup[n/2,3n/4),
 \quad x+y+1<n,\quad \rho<-n/3\ \text{or}\ 0<\rho<n/3.
\]
For error counts the \emph{relevant} diagonals are all sums and the
differences with $|\rho|<3n/4$. Call a diagonal \emph{exterior} if
$x+y+1\notin[2n/3,4n/3]$ for a sum or $|\rho|>5n/8$ for a difference.

\begin{table}[!htb]
\centering
\caption{Switch windows in cell units. Displacements measure cut
positions relative to anchors.}\label{tab:windows}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
Word & $H$ & $A$ & $B_1$ & $C$ & $S$ & $L$ & $M$ & $R$\\
\midrule
Index & $y$ & $x$ & $x$ & $x$ & $x+y$ & $y-x$ & $y-x$ & $y-x$\\
Offset $o$ & $1/2$ & $1/2$ & $1/2$ & $1/2$ & $1$ & $0$ & $0$ & $0$\\
Anchor & $n/2$ & $n/4$ & $n/2$ & $3n/4$ & $n$ & $-n/3$ & $0$ & $n/3$\\
Displacement & $h$ & $a$ & $b$ & $c$ & $s$ & $l$ & $m$ & $r$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Entry]\label{lem:entry}
Let $X=\sqrt n\ge2\cdot10^{14}$ and suppose each army has at least
$\alpha n^2-n/160$ queens. Up to symmetry, any completion has
form~\eqref{eq:words} after choosing exterior diagonal bits to preserve all
agreements. At most $100X$ axes and $6000X$ relevant diagonals disagree with
the reference at their centres. The same orientation works after relabelling
one vacant axis.
\end{lemma}

Paper~I bounds the number of errors. To exclude even one error far from a
switch, we need an identity that allows arbitrary changes nearby.

\subsection{Mass and moments}
Write $[P]$ for an indicator and $u_+=\max(u,0)$. To \emph{pack} $f$, replace
it by the step $[i<k]$ of equal mass, where $k$ is the unique integer with
$\sum_i(f(i)-[i<k])=0$. A capital letter denotes a word when applied to an
index and its cut $k$ otherwise. Its displacement is $\bar k$ minus the
anchor. Define
\begin{align}
 g&=h+3a-2b+3c+s+2l-3m+2r \notag\\
  &=H+3A-2B_1+3C+S+2L-3M+2R-7n/2,\label{eq:g}\\
 Z&=-(h^2+a^2+b^2+c^2)/2-s^2/4,\notag\\
 w&=Z-l^2/4-r^2/2+ha+cs-am+hr-bl+sl/2,\label{eq:wz}\\
 z&=Z-l^2/2-r^2/4+hc+as-cm+hl-br+sr/2.\notag
\end{align}
Thus $g\in\ZZ-7n/2$. For each axis word $i$, let its \emph{moment} $M_i$ sum
the distances from the packed threshold over all line centres where the word
and step disagree. Set $M_{\rm ax}=M_H+M_A+M_{B_1}+M_C$. For $i=S,L,R$ pack
even and odd indices separately, taking midpoints between consecutive centres
in each class. By mass conservation the thresholds differ from the overall
threshold by $-\eta_i,+\eta_i$, respectively. Compute $M_i$ within classes and
add. Put
\[
 P_i=\eta_i^2+2M_i,\qquad
 \Pi_-=\sum_{\rho<0}(-\rho)(1-M(\rho)),\qquad
 \Pi_+=\sum_{\rho>0}\rho M(\rho).
\]
Let $W_c,B_c$ count agreements on $\ZZ^2$ for the four central tests $H(y)$,
$1-B_1(x)$, $S(x+y)$ and $1-M(y-x)$.

\begin{lemma}[Switch identity]\label{lem:expansion}
For arbitrary words in the windows, put $T_0=\alpha n^2+1/2-M_{\rm ax}$.
Then
\begin{equation}\label{eq:expansion}
\begin{aligned}
 W&=T_0+ng/12+w-(P_S+P_L+2P_R)/4+\eta_S\eta_L/2-\Pi_-+W_c,\\
 B&=T_0-ng/12+z-(P_S+P_R+2P_L)/4+\eta_S\eta_R/2-\Pi_++B_c .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For steps, start with the white rectangle $0\le x<A$, $0\le y<H$. Throughout
it $x+y<S$ and $y-x\ge L$. Remove the parts $y-x<M$ and $y-x\ge R$, of sizes
\[
 \sum_{x=0}^{A-1}(x+M)_+=A^2/2+Am+\Pi_-,
 \qquad
 (H-R)(H-R+1)/2=(H-\bar R)^2/2-1/8.
\]
In $B_1\le x<C$, $0\le y<H$ we have $y-x<R$. The part $y-x\ge M$ contributes
$W_c$, while $y-x<L$ contributes
\[
 \sum_{x=B_1}^{C-1}\min(x+L,S-x)=
 \frac{C^2-B_1^2}{2}+(C-B_1)\bar L
 -\frac{(2C+\bar L-\bar S)^2}{4}+\frac{[L\equiv S\bmod2]}4 .
\]
Indeed the sum of $(2x+L-S)_+$ is $\fl{(2C-1+L-S)^2/4}$.
The orders used here are
\begin{gather*}
 H+A<\bar S,\quad \bar L<-A,\quad 0<A+m<H,\quad 0<H-\bar R<A,\\
 H-B_1<\bar R,\quad 0<B_1+m,\quad H-m<C,\\
 0<B_1+\bar L,\quad C+\bar L<H,\quad C<\bar S,\quad
 2B_1<\bar S-\bar L<2C .
\end{gather*}
In particular the central white cell centres lie in $[2n/5,3n/5]^2$. A
half-turn and colour exchange give black with displacements
$(-h,-c,-b,-a,-s,-r,-m,-l)$. The sum cut becomes $2n-1-S$ and the difference
cuts become one minus the old cuts in reverse order. The script
\texttt{margins.py} checks the affine order and containment conditions at the
$256$ window vertices and verifies the polynomial parts $\alpha n^2+ng/12+w$
and $\alpha n^2-ng/12+z$ on the $45$ pair sums (with repetition) of unit
vectors in $n$ and the eight displacements. These determine both homogeneous
quadratics.

For general words give step $[i<k]$ weight $f(k-1)-f(k)$. These signed weights
sum to one and reproduce $f$ pointwise. Each agreement indicator is affine in
each word separately, so averaging over the product of the eight measures
gives the exact counts, including $W_c,B_c$ by uniform containment.

Write $\EE$ for this signed average and $U=\bar k$ for a step threshold.
Moving one step adds one unit of mass, so $\mu=\EE U$ is the packed threshold.
Crossing $i+o$ increases $U^2$ by $2(i+o)$. Hence
\[
 \EE U^2-\mu^2=2\sum_i(i+o-\mu)(f(i)-[i+o<\mu]).
\]
The sum is the moment about the overall step. On class $j\bmod2$
the step threshold is $U_j=U-(-1)^{k-j}/2$. The same mass calculation
gives $\EE U_j=\mu-(-1)^j\eta$, with
$\eta=\EE((-1)^k)/2$. A step of length two changes the square by
four times the crossed centre. Averaging the two identities gives
$\EE U^2+1/4=\mu^2+\eta^2+2M_i$. Also
$\EE[L\equiv S\bmod2]/4=1/8+\eta_L\eta_S/2$ by independence.
For black both parity signs change. Cross terms factor, the two
$\Pi$ terms are linear in the middle word and the constants sum to
$1/8+1/8+1/4=1/2$. This proves~\eqref{eq:expansion}.
\end{proof}

\subsection{The common excess of two colours}\label{subsec:translation}
Set $x'=x+\tfrac12-B_1$, $y'=y+\tfrac12-H$. The translated indices $t=x'+y'$
and $v=y'-x'$ have opposite parities. Put
\[
 u=b-h,\quad e=h+b-s,\quad \delta=m+u,\quad
 D_v=1-M(v-u),\qquad D^0_v=[v>0]+\tfrac12[v=0].
\]
Since $v=\rho+u$ for the raw difference $\rho=y-x$,
\begin{equation}\label{eq:translate}
 \sum_v(D_v-D^0_v)=-\delta,\qquad
 \Pi_-+\Pi_+=\frac{m^2-\delta^2}{2}-\sum_v v(D_v-D^0_v).
\end{equation}
Before translation the mass is $-m$ and the first moment is
$-\Pi_--\Pi_+$. The reference change has mass $-u$ and
$\sum_\rho \rho(D^0_\rho-D^0_{\rho+u})=u^2/2$, by summing
consecutive integers with half weights at the ends.

The packed central tests for white are $y'<0$, $x'>0$, $t<-f_j$, where
$j=v\bmod2$ and $f_j=e+(-1)^{j-u}\eta_S$. Thus $f_j\equiv j\bmod2$ and
$\{f_0,f_1\}=\{e+\sigma,e-\sigma\}$ with $\sigma=|\eta_S|$. At fixed $v$ the
exact pair counts are
\begin{equation}\label{eq:pairs}
\begin{array}{c|cc}
  &\text{white}&\text{black}\\ \hline
 \text{row and column} & r_-=(-v)_+ & r_+=v_+\\
 \text{sum and column} & s_-=(-(v+f_j)/2)_+ & s_+=((v+f_j)/2)_+
\end{array}
\end{equation}
The actual words add the \emph{same} excess $U_v\ge0$ to both counts in the
first row and $V_v\ge0$ to both in the second. Indeed the difference of the
counts is unchanged, since $ab-(1-a)(1-b)=a+b-1$ and the edits to each test
have zero net mass ($2x'+v$ runs through a full parity class). One reference
entry in each row vanishes. Moreover
\begin{equation}\label{eq:sums}
 \sum_v U_v=M_H+M_{B_1},\qquad
 \sum_v V_v=M_S/2+2M_{B_1}.
\end{equation}
Start with packed tests and use the white counts. Moving a white column left
through distance $d$ gains $d$ row indices and $d$ sum indices on each parity.
The total distance moved is $M_{B_1}$. Fix the resulting white column
indicator $C_0$ in translated coordinates. Moving a white row from $y'$ to
$y'+1$ gains $\sum_v(C_0(y'+1-v)-C_0(y'-v))=1$. A sum move by two gives the
same telescoping sum with argument $(t-v)/2$ on the corresponding class. Pair
all missing bits of the packed steps with the added ones. Their total numbers
of moves are $M_H,M_S/2$. All differences summed here have finite support.

\subsection{Entering the windows at price one half}

\begin{proof}[Proof of Lemma~\ref{lem:entry}]
Pad to $N=12\ce{n/12}$, extending the completion without moving queens. For
smaller army size $m'$ put $L_0=\alpha-m'/N^2+55/(128N^2)$. When
$L_0\le1/45\,158\,400\,000$, Paper~I~\cite[Theorem~1.4(i)]{Density} gives an
orientation with axis and pencil error counts $d_a,d_p$ satisfying
\[
 d_a^2\le1500N^2L_0,\qquad d_a+d_p\le2608N\sqrt{L_0}+84 .
\]
In our transposed convention this counts all sums and the middle three
quarters of the differences, as above. Here
$N^2 L_0\le n/160+\alpha(22n+121)+55/128\le4n$, so the hypothesis holds.
Restricting the orientation to the small board moves the origin by at most
$11$ on each axis. The four axis cuts move by at most $23$ and the four pencil
cuts and two range ends by at most $35$ each, including the change to cell
centres. Allowing $500$ extra errors covers these changes, ties and one vacant
axis change. This gives the asserted $100X,6000X$ bounds, also with room for
the four axis cut cells and the pencil cut cells.

Restore erroneous lines away from switches in three stages, axes first, then
exterior and finally interior diagonals. Table~\ref{tab:margins} gives the
minimum margins for the first and last stages. The margin is the excess of
eligible length in the reference colour over that in the other colour, testing
only the three crossing lines. On axes assign the unmeasured difference tails
the worst colour at each cell.
\begin{table}[!htb]
\centering
\caption{Reference margins on the unit square outside the excluded
neighbourhoods. Endpoints at the stated distances are included.}
\label{tab:margins}
\begin{tabular}{@{}lllr@{}}
\toprule
Line & Range & Minimum distance from switches & Margin $\times192$\\
\midrule
Row & $[0,1]$ & $1/48$ & 8\\
Column & $[0,1]$ & $1/48$ & 4\\
Sum & $[2/3,4/3]$ & $1/48$ & 4\\
Difference & $[-5/8,5/8]$ & $1/48$ from $\pm1/3$, $1/32$ from $0$ & 3\\
\bottomrule
\end{tabular}
\end{table}
The check in \texttt{margins.py} uses all $354$ eligible points of the $1/96$
mesh. On axes the section endpoints have slopes $0,\pm1$ and intercepts in
twelfths. On diagonals the slopes are $0,1/2,1$ or $0,-1/2,-1$ and the
intercepts are in twenty-fourths. Their order is fixed between mesh points, so
lengths are affine there. At mesh points all endpoints lie on the $1/192$
grid, making integration by the $192$ midpoints exact.

Fewer than $16$ boundaries, endpoints included, cost at most $64$ in rounding
and ties. Each changed crossing line costs at most two. Each restoration in
the first or last stage therefore gains in $(W+B)/2$ at least
\[
     (3n/192-64-2(100X+6000X))/2\ge n/130.
\]
The error counts only decrease. To see why the exterior stage preserves
agreements, allow $n/48$ either way at each axis cut. A cell with two black
axes has sum coordinate above $2n/3$, one with two white axes has sum
coordinate below $4n/3$, and the row forces the reference colour for
$|\rho|>5n/8$. All remaining changes lie in the windows since $n/48+1<n/46$
and $n/32+1<n/30$.

Let $j$ count restorations in the first and last stages. Both final counts are
at least $\alpha n^2-n/160-jn$. By signed mass the absolute axis displacements
sum to at most $100X$ and each pencil displacement has magnitude at most
$6000X$. By~\eqref{eq:pairs}--\eqref{eq:sums},
\[
 W_c-\Pi_-\le M_H+M_{B_1}+
       \sum_\rho\big((-\rho-u)_+-(-\rho)_+\big)(1-M(\rho)).
\]
At most $6000X+|u|+1$ nonzero summands occur, each at most $|u|$. Reflect for
black. The parity terms in~\eqref{eq:expansion} are nonpositive, and the six
cross terms in either quadratic sum to at most $6(6000X)^2$. The two lower
bounds now give $|g|\le12(5\cdot10^8+j)$.

For the sum, only one colour can contribute at each $v$. Hence
\[
 W_c+B_c\le M_H+M_{B_1}-\sum_v v(D_v-D^0_v).
\]
To apply~\eqref{eq:translate}, put $\mathbf x=(h,a,b,c,s,l,r)$. Both
$m_0=m+g/3$ and $\delta_0=m_0+u$ depend only on $\mathbf x$. For white and
black weights (\emph{prices}) $p$ and $q=1-p$, define
\begin{equation}\label{eq:form}
 \begin{aligned}
 Q_p(\mathbf x)&=-p\,w|_{m=m_0}-q\,z|_{m=m_0}
                        -p(\delta_0^2-m_0^2)/2,\\
 \ell_p(\mathbf x)&=p(h+a-b)+qc .
 \end{aligned}
\end{equation}
Since $\delta^2-m^2=2um+u^2$, replacing $m_0$ by $m$ in $-Q_p$
adds $g\ell_p/3$. With $p=1/2$ we obtain
\[
 (W+B)/2\le\alpha n^2+1/2-Q_{1/2}(\mathbf x)+g\ell_{1/2}(\mathbf x)/3 .
\]
The leading minors of $Q_{1/2}$ are
$5/12,59/144,1/6,61/576,7/768,65/36864,1/24576$
(\texttt{ray.py}). Thus if $j\ge1$,
\[
 jn/130-n/160\le1/2+200X(5\cdot10^8+j)<jn/130-n/160,
\]
since $|\ell_{1/2}|\le50X$ and $X\ge2\cdot10^{14}$. Thus $j=0$. Only the
exterior choices remain. Relabelling a vacant axis leaves the argument valid
in the same orientation.
\end{proof}

\section{A weighted bound at the centre}\label{sec:central}

The pairs in~\eqref{eq:pairs} share a column test. Charging both excesses in
full would count the column moment three times by~\eqref{eq:sums}. We split
the charge on each difference diagonal and bound the remaining cost by an integral.

Fix $10^8p\in[42522410,42522411]$ and $10^8\theta\in[7112933,7112934]$. Set
\begin{equation}\label{eq:central-params}
\begin{gathered}
 q=1-p,\quad d=q-p,\quad \lambda=\theta e_+,\qquad
 K=\frac{qd}{2(2p-q)},\qquad
 P_0=\frac14-\frac{p^2}{4(1+q)}-\frac{q^2}{4(1+p)},\\
 f^+=e+\sigma,\quad f^-=e-\sigma,\qquad
 \Phi_0=\frac{\lambda^2}{2p}+K(e-\lambda/d)_+^2 .
\end{gathered}
\end{equation}
Let $z_c$ count disagreements of $B_1$ with its packed step. Set $M_b=M_{B_1}$
and define the adjusted central contribution
\begin{equation}\label{eq:central-J}
 J_c=pW_c+qB_c+\sum_v(pv+\lambda)(D_v-D^0_v)-\Phi_0.
\end{equation}

\begin{lemma}[Central bound]\label{lem:central}
For the arbitrary words of Section~\ref{subsec:translation},
\begin{align}
 J_c&\le 0.86M_H+0.999M_b+13z_c+M_S/2+(K+0.007)\sigma^2+40
       \label{eq:fine}\\
 &\le M_H+M_b+M_S/2+P_0\sigma^2+169040.\label{eq:rough}
\end{align}
For each $v$ compare the reference scores
\begin{equation}\label{eq:central-comparison}
 p\min(r_-,s_-)+pv+\lambda\quad (D_v=1),\qquad
 q\min(r_+,s_+)\quad(D_v=0),
\end{equation}
with lengths from~\eqref{eq:pairs}. Let $\mathcal L$ be the sum over $v$ of
the loss from choosing the actual bit instead of a maximiser. Then
\begin{equation}\label{eq:second}
 J_c\le K\sigma^2+40+q(M_H+3M_b+M_S/2)-\mathcal L .
\end{equation}
\end{lemma}

\subsection{The reference contribution}
We first prove~\eqref{eq:second}, which measures the cost of wrong bits. For
$f=f_{v\bmod2}$ let $H(v,f)$ be the larger score
in~\eqref{eq:central-comparison} less $(pv+\lambda)D^0_v$. Extend to real $v$
at fixed $f$. With $i_0=\lambda/p$, $j_0=\lambda/d$, we claim
\begin{align}
 \Phi(f):=\int_{\RR} H(v,f)\,dv
 &=\frac{\lambda^2}{2p}+\frac p2\{(i_0-f)_+^2-(-f)_+^2\}
                  +K(f-j_0)_+^2,\label{eq:Phi}\\
 \sum_v H(v,f_{v\bmod2})&\le \tfrac12(\Phi(f^+)+\Phi(f^-))+40
                 \le\Phi_0+K\sigma^2+40 .\label{eq:sumPhi}
\end{align}
For $v=-t<0$ the integrand is
$(\lambda-p\min(t,(t+f)_+/2))_+$. If $f\ge i_0$ this is a triangle
of area $\lambda i_0/2$. If $0\le f<i_0$, the slope changes from
$-p$ to $-p/2$ at $f$, adding $p(i_0-f)^2/2$. For $f<0$ a plateau
of width $-f$ precedes a triangle of width $2i_0$. For $v>0$ the
integrand is $(dv-\lambda-q\min(v,(v-f)_+/2))_+$. It is zero unless
$f>j_0$, in which case the triangle of height $d(f-j_0)$ with
slopes $d,d-q/2$ gives the last term of~\eqref{eq:Phi}.

On each parity compare the sum with half the integral over cells of width two
centred at the samples. Affine pieces give equality. There are at most six
breaks away from zero. Slopes have magnitude at most one, and the value at
zero averages the one-sided limits. Allowing both sides of each break costs at
most $20$ per parity.

If $e\le0$, then $\lambda=0$, $f^-\le0$ and $f^+\le\sigma$. If $e>0$, then
$0<i_0<j_0<e$ and the braced contribution in~\eqref{eq:Phi} is at most
$K(j_0-f)_+^2$. For $0\le f<i_0$ use $(i_0-f)j_0\le(j_0-f)i_0$. For $f<0$
compare constant and linear terms in $-f$, using $2Kj_0^2\ge pi_0^2$ and
$2Kj_0\ge pi_0$ from the parameter box. Averaging the squares
gives~\eqref{eq:sumPhi}. A central agreement must pass both pair tests, so the
smaller pair count bounds each triple count. The selected bits lose
$\mathcal L$ and the actual lengths gain at most $q(U_v+V_v)$ per section.
Summing by~\eqref{eq:sums} proves~\eqref{eq:second}.

\subsection{Sharing the two excesses}
To prove~\eqref{eq:fine} we assign separate weights to the row and sum tests.
For real $v$ put
\begin{equation}\label{eq:weights}
 b_f(v)=
 \begin{cases}
 \min\{p,\lambda/(r_--s_-)\},&r_->s_-,\\
 \min\{q,(dv-\lambda)_+/(r_+-s_+)\},&r_+>s_+,\\
 0,&\text{otherwise},
 \end{cases}
 \quad
 a_0(v)=q-[v>\max(f^+,0)]b_{f^-}(v).
\end{equation}
The row weight $a_0$ serves both parities. With $f=f_{v\bmod2}$, the
contribution at $v$ to $J_c+\Phi_0$ is at most
\begin{equation}\label{eq:section}
 H(v,f)+a_0(v)U_v+b_f(v)V_v .
\end{equation}
For $v>\max(f^+,0)$, the gap $r_+-s_+=\min(v,(v-f)/2)$ is positive and
nonincreasing in $f$. Hence $b_f\ge b_{f^-}$ there and $a_0+b_f\ge q$
everywhere. It remains to split the chosen price within these capacities
without exceeding the reference maximum in~\eqref{eq:central-comparison}.

For equal lengths any such split works. If the row is shorter, charge it in
full. Indeed $r_+<s_+$ implies $a_0=q$, while $r_-<s_-$ implies $a_0\ge p$
(where the subtraction applies, $v<-f\le-f^-$ gives $b_{f^-}\le d$). If the
sum is shorter, charge it $b_f$ and the row the balance. Unless this puts the
whole price on the sum, the respective white and black bounds before
subtracting $(pv+\lambda)D_v^0$ are
\[
 pr_-+pv+\lambda-b_f(r_--s_-)=0,\qquad
 qr_+-b_f(r_+-s_+)\le pv+\lambda .
\]
In each case the other colour offers at least this much,
proving~\eqref{eq:section}.

Put $A(a)=a(-\infty)+\operatorname{Var}_+(a)$, taking the supremum of sums of
positive increments over increasing finite lists for the positive variation.
We claim $A(b_f)\le1$ and $A(a_0)\le2q-2d=2p<0.86$. On $v=-t<0$ the
denominator in the first branch is $\min(t,(t+f)/2)$ where positive. The
branch rises to at most $p$ before dropping to zero. On $v>\max(f,0)$ the
uncapped positive formulas are $d-\lambda/v$ and $2d+2(df-\lambda)/(v-f)$,
agreeing at a change of denominator. If $f>\lambda/d$ the weight jumps to $q$
and decreases to $2d$. Otherwise it increases weakly to $2d$. This proves both
bounds, since the term subtracted in $a_0$ has downward variation at most
$q-2d$. Each total variation is at most two.

Repeat the moves proving~\eqref{eq:sums}, now with the weights in
\eqref{eq:section}. For a row move by one the gain is
\[
 \sum_v a_0(v)(C_0(y'+1-v)-C_0(y'-v))
 =a_0(-\infty)+\sum_v(a_0(v+1)-a_0(v))C_0(y'-v)
 \le A(a_0).
\]
The boundary term uses the right tail of $C_0$. On either sum
parity, moving by two gives the same comparison on a lattice of
spacing two with weight $b_f$. Thus replacing packed rows and
sums by the actual words costs at most $0.86M_H+M_S/2$.

\subsection{The remaining column cost}
For $\epsilon=\pm1$ put
\[
 T_c(x)=a_0(x)+b_{f^+}(2x-f^+)+b_{f^-}(2x-f^-)-0.999,\qquad
 G_\epsilon(u)=\int_0^u T_c(\epsilon t)\,dt .
\]
We will verify
\begin{equation}\label{eq:integral}
 \sum_{\epsilon=\pm1}\int_0^\infty (G_\epsilon(u))_+\,du
       \le 0.007\sigma^2.
\end{equation}
With rows and sums packed, the excesses are linear in the column edits. Mass
conservation lets us subtract the tests at column zero, $[v<0]$ and $[v<-f]$.
An edit at $x'=-\epsilon u$ has sign $\epsilon$. Its signed coefficient sums
$a_0$ between $0$ and $\epsilon u$ and each $b_f$ on its parity between $-f$
and $2\epsilon u-f$, with endpoints determined by the tests. Replacing each
sum by the integral divided by the mesh spacing gives $0.999u+G_\epsilon(u)$.
The error per weight is at most its total variation plus two for the ends,
hence at most $12$ per edit.

Since $|T_c|\le2$, $G_\epsilon(u)$ is at most one plus the integral of its
positive part over the unit interval centred at $u$. For each sign these
intervals have disjoint interiors. Thus~\eqref{eq:integral} bounds the column
cost by $0.999M_b+13z_c+0.007\sigma^2$, proving \eqref{eq:fine}. Placing the
$z_c/2$ edits on either side at the nearest half-integers gives
$M_b\ge z_c^2/4$, so $13z_c-M_b/1000\le169000$. Together with $P_0-K>0.0074$
(\texttt{rigidity.py}) this gives~\eqref{eq:rough}.

\paragraph{Finite check of~\eqref{eq:integral}.}
By homogeneity normalise $|e|+\sigma=1$, possible since $f_0,f_1$ have
opposite parities. For $e\ge0$ and $e\le0$ respectively,
\[
  (f^+,f^-)=(1,1-2\sigma)\quad\text{or}\quad (2\sigma-1,-1),
   \qquad 0\le\sigma\le1 .
\]
For $x\ge4$ the two sum weights are $2d+(df-\lambda)/(x-f)$ and the
subtraction in $a_0$ is $2d+2(df^--\lambda)/(x-f^-)$. The caps are inactive,
giving $T_c(x)\le-p+0.001+2d+(2d+\theta)/3<0$. For $x\le-4$ the upper bound is
$-p+0.001+2\theta/3<0$. It suffices to verify the area up to $4$ in both
directions and $G_\epsilon(4)\le0$.

On $k/n'\le\sigma\le(k+1)/n'$ the script \texttt{integral.py} uses mesh $1/m'$
with $m'=2n'$ and encloses $f^\pm,\lambda$ by endpoint ranges. For $v=2x-f$
the positive white and black denominators are $\min(-v,f-x)$ and
$\min(v,x-f)$. For each possible branch divide the upper numerator by the
lower denominator, rounding up in units of $10^{-8}$ and applying the upper
cap. Use zero for zero numerator and the cap for positive numerator with
nonpositive denominator bound. Take the larger result. On intervals to the
right of $\max(f^+,0)$ subtract a lower bound for $b_{f^-}(x)$ using the lower
numerator, upper denominator $\min(x,(x-f^-)/2)$ at the appropriate endpoints,
lower cap and downward division. Isolated endpoints do not affect area.

Accumulate upper slopes to bound $G_\epsilon$ at mesh points in units of
$10^{-8}/m'$. The chord between consecutive bounds dominates $G_\epsilon$
throughout the cell. By convexity, sum the positive parts of both endpoint
bounds over all cells and both directions. The trapezoid test at the least
$\sigma$ requires this integer to be at most $2\cdot700000(2k)^2$. If this or
the terminal test fails, bisect the parameter interval and double $m'$.
Starting at $n'=75$ gives $172$ and $105$ final intervals, with largest
denominators $1200$ and $150$ respectively. This proves
Lemma~\ref{lem:central}.

\section{From a high score to a ray}\label{sec:inverse}

The critical white price fixes the leading loss and confines the cuts to a
neighbourhood of one ray. Varying the price then locates them \emph{along} the
ray. We use the same price on every line.

\subsection{The sextic and the square completion}
The largest root of~\eqref{eq:sextic} lies in $[t_-,t_+]$, where
\[
 t_-=6.686646783415117158328016374,\qquad t_+=t_-+10^{-27}.
\]
Here $P$ changes sign and $P'>0$ (all six roots are isolated in
Section~\ref{sec:spacing}). For $|t-t_*|\le10^{-9}$ set
\begin{equation}\label{eq:constants}
\begin{aligned}
 D_1(t)&=7t^6+450t^5-2357t^4+2312t^3+1345t^2-186t-3,\\
 J_1(t)&=21t^5+5t^4-192t^3-232t^2+171t+3,\\
 p&=(t-1)/(2t),\qquad q=1-p,\quad d=q-p=1/t,\\
 \theta(t)&=\frac{(t-1)J_1(t)}{tD_1(t)},\qquad
 \mu(t)=\frac{P(t)}{2D_1(t)},\qquad c(t)=\frac1{24t},\\
 \kappa(t)&=-\frac{(t^2-1)(t^4-46t^3+120t^2-26t-1)}{2D_1(t)},\\
 \xi^2&=\frac{D_1(t_*)}{12t_*^2P'(t_*)},\qquad
 \xi>0,\qquad c_*=c(t_*),\qquad\beta=\xi\kappa(t_*).
\end{aligned}
\end{equation}
Stars denote evaluation at $t_*$. Thus $\mu_*=0$, $c'_*+\mu'_*\xi^2=0$ and
$2t_*^2\mu'_*\xi^2=1/12$. We use
\begin{gather}
 0.00623132461101616<c_*<0.00623132461101617,\notag\\
 0.00796968773616192<\beta<0.00796968773616193,\notag\\
 0.1488<\xi<0.149,\quad 0.05<\kappa_*<0.054,\quad
 \mu'_* >0.042,\quad 16\mu'_*\xi-\kappa_*>1/25,\label{eq:bounds}\\
 |c''|\le1,\qquad|\mu''|\le10,\qquad|\kappa'|\le10.\notag
\end{gather}
The pair $(p,\theta)$ lies in the box of Section~\ref{sec:central}. The
scripts \texttt{ray.py} and \texttt{rigidity.py} use rational Horner intervals
and the quotient rule, with derivatives bounded on
$[t_--10^{-9},t_++10^{-9}]$.

In the order $\mathbf x=(h,a,b,c,s,l,r)$, define $\mathbf R(t)$ by the
coefficient rows of $D_1(t)\mathbf R(t)$ in powers $t^6,\ldots,1$,
\[
 \begin{pmatrix}
 7&-154&-395&788&1169&150&3\\
 -5&277&-702&910&-1645&45&0\\
 -9&632&-1445&580&-671&-204&-3\\
 -5&291&-466&-578&695&63&0\\
 -9&28&517&-944&-847&132&3\\
 5&-392&995&-1960&3147&-224&-3\\
 5&-392&115&1208&443&-256&-3
 \end{pmatrix}.
\]
Then $\|\mathbf R_*\|_\infty<2$. With $y=e_+=(h+b-s)_+$ and
$\lambda,K,P_0,\Phi_0$ as in~\eqref{eq:central-params}, we have
\begin{align}
 e(\mathbf R)&=1,\qquad \ell_p(\mathbf R)-\theta=-6\kappa,\qquad
 Q_p(\mathbf x)\ge\|\mathbf x\|_2^2/200,\label{eq:ray}\\
 -Q_p(\mathbf x)+\lambda\delta_0+\Phi_0
   &=-Q_p(\mathbf x-y\mathbf R)-\mu y^2.\label{eq:complete}
\end{align}
Here $\Phi_0=(\theta^2/(2p)+K(1-\theta/d)^2)y^2$. Since $t(Q_p-I/200)$ is
affine in $t$, positivity follows by testing the seven leading minors at both
outer endpoints. For~\eqref{eq:complete} the case $y=0$ is immediate. For
$y=e$ test the $28$ pair sums of unit vectors. As $K=(t+1)/(2t(t-3))$,
clearing $t(t-3)D_1^2$ leaves degree at most $14$. Thus the $20$ nodes
$7,\ldots,26$ used in \texttt{ray.py} suffice, also for the linear and shift
identities.

\subsection{Three price comparisons}
Throughout this section let $n$ be odd and suppose
\begin{equation}\label{eq:entry}
 \text{each army has size at least } T(n)-h_0,\quad h_0\ge0,\quad
 U=h_0+200000,\qquad X\ge10^9 U .
\end{equation}
By~\eqref{eq:bounds}, $T(n)-h_0\ge\alpha n^2-n/160$. Apply
Lemma~\ref{lem:entry}. Since $g\in\ZZ+1/2$, a half-turn and colour exchange if
necessary give $g>0$.

The terms in the offsets in $pW+qB$ from~\eqref{eq:expansion} sum to
\[
 -P_0\sigma^2-\frac{1+q}4
   \left(\eta_L-\frac{p\eta_S}{1+q}\right)^2
 -\frac{1+p}4\left(\eta_R-\frac{q\eta_S}{1+p}\right)^2 .
\]
Bound $-p\Pi_--q\Pi_+$ by $-p(\Pi_-+\Pi_+)$ in~\eqref{eq:translate}. Replacing
$pv$ by $pv+\lambda$ in the sum adds $\lambda\delta$ outside.
Now~\eqref{eq:rough} absorbs $J_c$ into the moments and offset costs.
Substituting $m=m_0-g/3$ in~\eqref{eq:form} and completing the square
by~\eqref{eq:complete} gives
\begin{equation}\label{eq:weighted}
 pW+qB\le \alpha n^2-\frac{gn}{12t}
 -Q_p(\mathbf x-y\mathbf R)-\mu y^2
 +\frac g3(\ell_p(\mathbf x)-\lambda)+169041 .
\end{equation}
\emph{Critical price.} At $t_*$, if $g\ge3/2$, then
$\ell_p(\mathbf x)\le100X\le dn/48$ gives $-gdn/12+50gX\le-dn/24-X$,
contradicting~\eqref{eq:entry}. Thus $g=1/2$. For any allowed $t$ put
$\mathbf z_t=\mathbf x-y\mathbf R(t)$. Use
$|\ell_p(\mathbf z_t)|\le2\|\mathbf z_t\|_2$ and~\eqref{eq:ray} to complete
the remaining scalar square,
\begin{equation}\label{eq:price}
 pW+qB\le\alpha n^2-c(t)n-\mu(t)y^2-\kappa(t)y
                    +169053-\|\mathbf z_t\|_2^2/400 .
\end{equation}

Write $\Delta=y-\xi X$. At $t_*$ this gives $\kappa_*\Delta\le h_0+169053$.

\emph{Fixed shift.} If $\Delta<0$, take $t=t_*-16/X$. Linearising $c,\mu$ and
replacing $\kappa$ by $\kappa_*$ costs at most $128+1280+160=1568$
by~\eqref{eq:bounds} and $y\le X$. The main terms in the upper bound differ
from $T(n)$ by
\[
 \frac{16\mu'_*}{X}(y^2-\xi^2 X^2)-\kappa_*\Delta
     \le(16\mu'_*\xi-\kappa_*)\Delta .
\]
Thus $|\Delta|\le25U$, so $0.14X<y<0.15X$ and $e=y$.

\emph{Adaptive shift.} Take $t=t_*+\Delta/(200X)$, still in range. The linear
change in $c(t)n+\mu(t)y^2$ is $\mu'_*(y/X+\xi)\Delta^2/200$. The second-order
error is at most $(1/2+5(0.15)^2)\Delta^2/200^2$, and
$\kappa(t)y-\beta X\ge-(0.054+10(0.15)/200)|\Delta|$. Hence
$\Delta^2/25000-|\Delta|/16\le h_0+169053$. Using
$|\Delta|/16\le\Delta^2/80000+79$ and returning to $t_*$ in~\eqref{eq:price} gives
\begin{equation}\label{eq:coarse}
\begin{aligned}
 |\Delta|&\le200\sqrt U,\qquad
 \|\mathbf x-e\mathbf R_*\|_2\le30\sqrt U,\qquad
 \|\mathbf x-\xi X\mathbf R_*\|_\infty\le430\sqrt U,\\
 p_*W+q_*B-T(n)+h_0&\le2U,\qquad
 \max(|W-T(n)|,|B-T(n)|)\le5U.
\end{aligned}
\end{equation}
Here $|\kappa_*\Delta|\le11\sqrt U$ and both prices exceed $2/5$.
By~\eqref{eq:g}, $m$ differs by at most $2200\sqrt U$ from its value on the
ray at $g=0$.

\subsection{Recovering the moments}
At $t=t_*$ suppress stars on prices and put $A_0=\eta_L-p\eta_S/(1+q)$,
$C_0'=\eta_R-q\eta_S/(1+p)$. Retaining $J_c$ in the derivation
of~\eqref{eq:price} gives
\begin{equation}\label{eq:budget}
 M_{\rm ax}+\frac{M_S+M_L+M_R}{2}
   +P_0\sigma^2+\frac{A_0^2+(C_0')^2}4-J_c\le2U.
\end{equation}
We decreased the coefficients of both outer moments and both squares and used
$h_0+|\kappa_*\Delta|+12+1/2\le2U$. Apply~\eqref{eq:fine} with
$13z_c\le M_b/2000+338000$ and $P_0-K>0.0074$ to obtain
\[
 0.14M_H+M_A+M_b/2000+M_C+(M_L+M_R)/2+
 \sigma^2/2500+(A_0^2+(C_0')^2)/4\le4U .
\]
In particular
\begin{equation}\label{eq:moments}
\begin{aligned}
 M_H&\le29U,\quad M_A,M_C\le4U,\quad M_b\le8000U,\quad
 M_L,M_R\le8U,\\
 |\eta_S|&\le100\sqrt U,\qquad |\eta_L|,|\eta_R|\le104\sqrt U .
\end{aligned}
\end{equation}
The cancellation of $M_S$ explains the need for a second estimate.
Applying~\eqref{eq:second} to~\eqref{eq:budget} with $q<0.575$ gives
\begin{equation}\label{eq:splitcost}
 \mathcal L+M_S/5\le2U+40+(3q-1)M_b\le6000U .
\end{equation}

\subsection{Locating the three middle cuts}
By~\eqref{eq:coarse}--\eqref{eq:moments},
$f=f_{v\bmod2}>\lambda/d>\lambda/p>0$. The white advantage
in~\eqref{eq:central-comparison} is
\begin{equation}\label{eq:roots}
 \begin{cases}
 \lambda+p(v-f)/2 & v\le-f,\\
 \lambda+pv & -f\le v\le0,\\
 \lambda-dv & 0\le v\le f,\\
 \lambda+pv-q(v+f)/2 & v\ge f .
 \end{cases}
\end{equation}
The roots of~\eqref{eq:roots} are $-\lambda/p,\lambda/d,(qf-2\lambda)/(2p-q)$.
By the slopes, a wrong bit costs at least one eighth of its distance to the
nearest root. Extend the ray to ten coordinates
$\mathbf v(t)=(h,a,b,c,m,l,r,i,j,g)$ by setting
\[
 (h,a,b,c,s,l,r)=\mathbf R(t),\quad
 g=0,\quad m=m_0,\quad i=\theta/p,\quad j=\theta/d ,
\]
with prices evaluated at $t$. Then $k=m+u+i+j=(q-2\theta)/(2p-q)$. After
clearing $2tD_1$ this identity has degree at most seven (\texttt{rigidity.py}
tests $16$ nodes). At $t_*$ the coordinates and their derived quantities satisfy
\[
 2.54<u_*<2.56,\quad 0.16<i_*<0.17,\quad
 0.47<j_*<0.48,\quad 1.56<k_*<1.57 .
\]
Since $q/(2p-q)<2.1$, each root lies within $600\sqrt U$ of its counterpart in
$\boldsymbol\tau=\xi X(-i_*,j_*,k_*)$ (Figure~\ref{fig:switches}B).

By~\eqref{eq:splitcost} the distances of wrong bits to their nearest roots sum
to at most $48000U$. Counting three roots on each parity lattice of spacing
two gives at most $6(100\sqrt U+1)$ sites within $100\sqrt U$ of a root. At
most $480\sqrt U$ more bits are wrong, giving at most $1100\sqrt U$ errors.
Comparing both parities with the single word switching at $\boldsymbol\tau$
(right-hand values at ties) adds at most $3(1200\sqrt U+1)$ errors. Hence
\begin{equation}\label{eq:middle-errors}
 \sum_{\rm errors}\min_j|v-\tau_j|
 \le48000U+\{1100\sqrt U+3(1200\sqrt U+1)\}600\sqrt U
 <3\cdot10^6 U.
\end{equation}
Individually the distances are below $48000U+600\sqrt U<50000U$,
so the windows are disjoint.

Partition at successive midpoints of the $\tau_j$. Pack each part to a single
step of equal mass. By the error count and one unit of rounding, the
half-integer thresholds $-i,j,k$ lie within $4800\sqrt U$ of the respective
$\tau_j$. Their signed mass in~\eqref{eq:translate} is $i+j-k=-\delta$, so
$k=m+u+i+j$. The three scalar moments sum to at most $3\cdot10^6 U$. Indeed
the first moment about $\tau_j$ relative to the ideal step splits into two
terms of the same sign, one for packing and one for translating the step.
Equal mass lets us measure the former about the packed threshold.

Collect the cuts in the vector and affine lattice
\begin{equation}\label{eq:coset}
 \begin{aligned}
 \mathbf z&=(h,a,b,c,m,l,r,i,j,g),\qquad
 \mathcal Z_n=(\ZZ^9+\zeta(n))\times\{1/2\},\\
 \zeta(n)&=(-n/2,-n/4,-n/2,-3n/4,-1/2,n/3-1/2,-n/3-1/2,1/2,-1/2).
 \end{aligned}
\end{equation}
Recover $s=g-h-3a+2b-3c-2l+3m-2r$, so $S=n+s-1/2$ is integral by oddness. We
have proved, without restricting the number of changes,
\begin{equation}\label{eq:near}
 \mathbf z\in\mathcal Z_n,\qquad
 \|\mathbf z-\xi X\mathbf v_*\|_\infty\le5000\sqrt U .
\end{equation}

\section{Nine independent cuts}\label{sec:program}

Splitting the middle switch gives ten cuts. The condition $g=1/2$ fixes $S$.
We prove that at most one exchange of difference labels suffices for optimal
balance.

\subsection{The integer program}
Take integer cuts $H,A,B_1,C,S,L,I,J,K,R$ in the raw indices, with
\begin{equation}\label{eq:ordered}
 \begin{gathered}
 0<H<n,\quad 0<A<B_1<C<n,\quad 0<S<2n,\quad -n<L<I<J<K<R<n,\\
 M=I-J+K,\qquad g=1/2\quad\text{in~\eqref{eq:g}} .
 \end{gathered}
\end{equation}
Here $K$ denotes a cut. Use Table~\ref{tab:windows} and set
\[
 -i=I-1/2+u,\qquad j=J-1/2+u,\qquad k=K-1/2+u=m+u+i+j .
\]
This gives the displacement coordinates~\eqref{eq:coset}. Write $b_Z(t)=[t<Z]$
except at $Z=S,L,R,K$, where we allow
\begin{equation}\label{eq:eta}
 \eta_Z\in(-1)^Z/2+2\ZZ,\qquad b_Z(t)=[t<Z-1/2-(-1)^t\eta_Z] .
\end{equation}
These are exactly the mass-preserving pairs of parity steps. The even-index
midpoint is odd and the odd-index midpoint even. The ordinary step has
$\eta_Z=(-1)^Z/2$. The white indicators are
\begin{equation}\label{eq:ten}
 b_H(y),\quad (b_A-b_{B_1}+b_C)(x),\quad b_S(x+y),\quad
              (b_L-b_I+b_J-b_K+b_R)(y-x).
\end{equation}
For $\eta=(\eta_S,\eta_L,\eta_R,\eta_K)$ impose the separation conditions
\begin{equation}\label{eq:ranges}
 \begin{gathered}
 e\ge100,\quad\max(|h|,|a|,|b|,|c|,|s|,|l|,|m|,|r|,|u|,e)\le n/100,\\
 2.50\le u/e\le2.60,\quad 0.16\le i/e\le0.18,\quad
 0.46\le j/e\le0.49,\quad 1.55\le k/e\le1.59,\quad
 \|\eta\|_\infty\le e/100 .
 \end{gathered}
\end{equation}
Substitute $s$ from~\eqref{eq:g} in~\eqref{eq:wz}. Define quadratic forms on
$\mathbf z$ (allowing real coordinates and variable $g$) and on $\eta$ by
\begin{equation}\label{eq:forms}
\begin{aligned}
 F_W(\mathbf z)&=w+\{-(u+i)^2+(u-j)^2-(u-k)^2\}/2,\\
 F_B(\mathbf z)&=z+(k^2-j^2)/2-(k-e)^2/4,\\
 Q_W(\eta)&=(\eta_S-\eta_L)^2/4+(\eta_R^2+\eta_K^2)/2,\\
 Q_B(\eta)&=(\eta_S-\eta_R)^2/4+(\eta_L^2-\eta_K^2)/2+(\eta_K+\eta_S)^2/4 .
\end{aligned}
\end{equation}
The packed agreement counts and final constraint are
\begin{equation}\label{eq:packed}
\begin{aligned}
 W_0&=\alpha n^2+n/24+3/4+F_W(\mathbf z)-Q_W(\eta),\\
 B_0&=\alpha n^2-n/24+5/8+F_B(\mathbf z)-Q_B(\eta),\\
 20|W_0-B_0|&\le e .
\end{aligned}
\end{equation}

\begin{proposition}[Exact reduction]\label{prop:program}
If $n$ is odd and $a(n)\ge T(n)-h_0$ with $h_0,U,X$ as
in~\eqref{eq:entry}, then
\begin{equation}\label{eq:program}
 \boxed{\displaystyle a(n)=\max_{\mathbf z,\eta}\mathcal A(W_0,B_0),\qquad
 \mathcal A(w,b)=\min\left(\fl{\frac{w+b}{2}},\fl{\frac{w+2b}{3}}\right)}
\end{equation}
over the admissible data~\eqref{eq:ordered}--\eqref{eq:packed}. At most one
exchange of two difference labels followed by trimming realises each
candidate. Every optimal placement meets every row and column, with one row
cut and three column cuts up to symmetry and colour exchange. Moreover
$b(n)-a(n)\le2$.
\end{proposition}

\subsection{The cost of irregular switches}
Temporarily omit $20|W_0-B_0|\le e$. Allow edits of zero net mass at each cut,
separately on each parity at $S,L,R,K$. Every edited index $t$ must satisfy
$|t+1/2-Z|\le e/100$ at cut $Z$, with $e/16$ allowed at $I,J,K$. These
neighbourhoods lie in the original windows. For instance $|u|+i\le1.18n/100$
leaves room for $e/16+1$ at $I$. Let $M_Z$ sum the distances of edited sites
from the appropriate midpoint. Pairing missing bits with extra bits shows that
the moments are nonnegative integers and are even at the four parity cuts.
With $M_b=M_{B_1}$, the counts become
\begin{equation}\label{eq:irregular}
\begin{aligned}
 W&=W_0-M_H-M_A-M_b-M_C-M_S/2-M_L/2-M_R-M_I+M_J-M_K,\\
 B&=B_0-3M_H-M_A-M_b-M_C-M_S-M_L-M_R/2-M_J+M_K/2 .
\end{aligned}
\end{equation}

\begin{proof}
Apply Lemma~\ref{lem:expansion} to the combined middle word
$b_I-b_J+b_K$. All middle changes have $v<u$, so $\Pi_+=0$.
Summing $(u-v)D_v$ for $v<u$ gives
\begin{equation}\label{eq:triangles}
 \Pi_-=\frac{(u+i)^2-(u-j)^2+(u-k)^2}{2}-\frac18
            +\frac{\eta_K^2-1/4}{2}+M_I-M_J+M_K .
\end{equation}
For ordinary steps the three terms are alternating triangular sums up to $u$.
Moving a bit of a decreasing step one unit right gives the moment signs. At
$K$ the scalar moment is $(\eta_K^2-1/4)/2+M_K$ by Lemma~\ref{lem:expansion}'s
second-moment calculation. Central white agreements would require
$x'\ge-e/100$ and $t\le-e+e/100$, hence $v=t-2x'\le-0.97e$ where $D_v=0$. This
proves the white formula.

Black requires $v\ge-2e/100$, so only the band $D_v=0$ between $J$ and $K$,
including its edited ends, contributes. It lies in $e/3<v<2e$ and contains
$3e/5\le v\le7e/5$. Each section has $v$ black axis agreements, since the two
edit windows are disjoint, each on the black side of the other test, and both
edits preserve mass. Remove the black row and white sum pairs. Their column
test is automatic, since $y'\ge-e/100$ and $2y'-v\le-e+e/100$ imply
$x'=y'-v<-e/100$.

Moving a black row one unit left near zero adds two removals even with the sum
word edited. Its bits at $2y'-v$ and $2y'-2-v$ can differ only for
$3e/5<v<7e/5$, so their differences telescope over all $v$ to two. Row edits
thus add $2M_H$ removals. With rows restored, moving a white sum two units
right near $-e$ adds one section satisfying $v>-t$ on its parity inside the
band, giving $M_S/2$ further removals.

Pack rows and sums. On raw parity $j_0=(y-x)\bmod2=(x+y)\bmod2$ put
$f=e+(-1)^{j_0}\eta_S$ and $k'=k-(-1)^{j_0}\eta_K$. The $(v-f)_+/2$ removals
correspond to $0<y'<(v-f)/2$. The remaining lengths are $v$ near $J$ and
$(v+f)/2$ near $K$. Moving white right at $J$ or left within a parity at $K$
therefore changes the black count by $-M_J+M_K/2$ in total.

As in~\eqref{eq:triangles}, $v$ sums over the packed band to
$(k^2-j^2)/2+(\eta_K^2-1/4)/2$. The removals on class $j_0$ sum to
\[
 \sum_{\substack{f<v<k'\\v\equiv f\bmod2}}(v-f)/2=(k'-f)^2/8-1/8
\]
since $k'-f$ is odd and $j<f$. Thus
\[
 \begin{aligned}
 B_c={}&(k^2-j^2)/2+(\eta_K^2-1/4)/2
       -\{(k-e)^2+(\eta_K+\eta_S)^2\}/4+1/4\\
       &-2M_H-M_S/2-M_J+M_K/2 .
 \end{aligned}
\]
Substitute in~\eqref{eq:expansion} to get the black formula.
\end{proof}

\subsection{Balancing by one exchange}
By~\eqref{eq:irregular} neither $W+B$ nor $W+2B$ can increase. These give the
two upper bounds in~\eqref{eq:program}. To attain their minimum when
$20|W_0-B_0|\le e$, start with the packed tests. Let $k_0=K-1/2-\eta_K+1$ be
the first white even index at $K$. Exchange the indicated difference labels,
doing nothing if $d_0=0$.
\[
\begin{array}{cclc}
 \text{Case}&d_0&\text{Indices}&(\Delta W,\Delta B)\\ \hline
 W_0\le B_0&\fl{(B_0-W_0)/2}&J-1,\ J-1+d_0&(d_0,-d_0)\\
 W_0>B_0&\fl{(W_0-B_0)/3}&k_0,\ k_0-2d_0&(-2d_0,d_0)
\end{array}
\]
The distances are at most $e/40$ and $e/30$ respectively. Since
$e/100+1+e/30\le e/16$, equation~\eqref{eq:irregular} applies. Fill all
agreements and trim the larger army.

\subsection{The unrestricted reduction}
\begin{proof}[Proof of Proposition~\ref{prop:program}]
Take any two armies of size at least $a(n)$. We check admissibility of the
packed data in~\eqref{eq:near}. First observe that whenever
\begin{equation}\label{eq:ray-tolerance}
 \|\mathbf z-\xi X\mathbf v_*\|_\infty\le10^{-5}\xi X,
 \qquad \mathbf z\in\mathcal Z_n,\quad X\ge2\cdot10^{14},
\end{equation}
the cuts are ordered, $0.14X<e<0.15X$ and~\eqref{eq:ranges} holds apart from
the separate offset condition. Indeed $u,i,j,k$ move by at most five times the
error, and $e$ by at most twenty times it. On the ray each ratio clears both
endpoints by more than $0.001$. After multiplication by $D_1$,
\texttt{ranges.py} checks each polynomial of degree at most six by forward
differences at $t=t_-+w(t_+-t_-)$, $w=0,\ldots,6$. The constant term dominates
the sum of the absolute remaining Newton coefficients, and
$|\binom{w}{j}|\le1$ on $[0,1]$. All displacements have magnitude below $2X$,
giving the raw orders. In~\eqref{eq:near} we have
$5000\sqrt U\le10^{-6}\xi X$.

Separate the last middle switch into its two parity steps, giving
the offset $\eta_K$. Its scalar moment is
$(\eta_K^2-1/4)/2+M_K$. By~\eqref{eq:moments}--\eqref{eq:middle-errors},
\[
 M_I+M_J+M_K\le3\cdot10^6 U,\qquad \|\eta\|_\infty\le2500\sqrt U .
\]
Each edited middle site lies within $50000U+4800\sqrt U$ of its scalar cut.
Elsewhere each distance from the packed midpoint is bounded by the
corresponding moment, with $M_S\le30000U$. Thus all edits and offsets lie
within $e/100$ of their scalar cuts, as required in~\eqref{eq:ten}.
Finally~\eqref{eq:coarse} and~\eqref{eq:irregular} give
\[
 \begin{aligned}
 |W_0-B_0|&\le10U+2M_H+(M_S+M_L+M_R)/2+2(M_I+M_J+M_K)\\
 &\le(10+58+15000+8+6000000)U\le e/20 .
 \end{aligned}
\]
Together with the exchange this proves~\eqref{eq:program}. In particular the
original packed data of \emph{every} optimum give $\mathcal A(W_0,B_0)=a(n)$.

Any positive axis moment or positive $M_S,M_L,M_R$ costs at least one in both
counts by~\eqref{eq:irregular}. Restoring that word would improve the optimum.
Thus for $a'=M_J$, $c'=M_K/2$, $i'=M_I$,
\begin{equation}\label{eq:surplus}
 W=W_0+a'-2c'-i',\qquad B=B_0-a'+c'.
\end{equation}
If $W_0\le B_0$, the sum bound gives $i'+c'\le1$ and
$W+B\le2a(n)+1$. If $B_0\le W_0$, the other bound gives
$i'+a'\le2$ and $W+2B\le3a(n)+2$. In either case at most two
extra queens are possible.

If an axis were vacant, relabel it. Lemma~\ref{lem:entry} excludes such a
change away from the switches in the same orientation. Near a switch it
changes $g$ by $\pm1,\pm2$ or $\pm3$ and $e$ by at most one. Exterior pencil
choices leave packed masses unchanged. Now $e$ remains positive. If $g<0$, a
half-turn and colour exchange would negate $e$,
contradicting~\eqref{eq:coarse}. If $g>0$, it must still equal $1/2$, also
impossible.
\end{proof}

\subsection{The thin direction}
At the critical price the weighted mean is stationary on the ray under
variations fixing $g$. The difference of the counts singles out one linear
form. Put $\gamma=\nabla(F_W-F_B)(\mathbf v_*)$ and $F=pF_W+qF_B$. Then
\begin{equation}\label{eq:stationary}
 \begin{aligned}
 F(\mathbf v(t))&=-\mu(t),\qquad
 (F_B-F_W)(\mathbf v(t))=2t^2\mu'(t),\\
 \nabla F(\mathbf v(t))&=-2\mu(t)\nabla e-2\kappa(t)\nabla g.
 \end{aligned}
\end{equation}
Substitute in~\eqref{eq:forms}. Since $D_1\mathbf v$ has degree at most six,
clearing $tD_1^2$ leaves degree at most $14$. The $20$ nodes of
\texttt{ray.py} suffice, using $F(v+w)-F(v)-F(w)$ for the derivative along $w$.

For $\mathbf w=\mathbf z-\xi X\mathbf v_*$ and $g=1/2$ this gives
\begin{equation}\label{eq:target-expansion}
\begin{aligned}
 W_0-T(n)&=q_*\xi X\,\gamma\cdot\mathbf w+F_W(\mathbf w)+3/4-Q_W(\eta),\\
 B_0-T(n)&=-p_*\xi X\,\gamma\cdot\mathbf w+F_B(\mathbf w)+5/8-Q_B(\eta).
\end{aligned}
\end{equation}
Indeed $\xi^2(F_B-F_W)(\mathbf v_*)=1/12$, cancelling the linear
difference $n/12$. The weighted gradient applied to $\mathbf w$
is $-\kappa_*$, giving the common term $-\beta X$.

\begin{lemma}[Inverse bound]\label{lem:inverse}
Under~\eqref{eq:entry} the original packed data satisfy
\begin{equation}\label{eq:inverse}
 \|\mathbf w\|_\infty\le5000\sqrt U,\qquad
 X|\gamma\cdot\mathbf w|\le10^{12}U .
\end{equation}
\end{lemma}
\begin{proof}
The admissibility estimates through $|W_0-B_0|\le6100000U$ used only
\eqref{eq:entry}. The first bound is~\eqref{eq:near}. In the difference
of~\eqref{eq:target-expansion}, each $F_W,F_B$ has absolute coefficient sum at
most $207$ (\texttt{rigidity.py}, \texttt{ranges.py}) and each offset cost has
magnitude at most $3\|\eta\|_\infty^2$. Hence
\[
 \xi X|\gamma\cdot\mathbf w|
 \le (6100000+414\cdot5000^2+6\cdot2500^2+1)U<0.14\cdot10^{12}U .
\]
\end{proof}

\section{The seventh root}\label{sec:spacing}

\subsection{An arithmetic projection}
The linear form in~\eqref{eq:inverse} factors through the integer projection
\begin{equation}\label{eq:pi}
 \pi(h,a,b,c,m,l,r,i,j)
   =(a+h+r,\ b+h+r-j,\ c-h-j,\ m,\ l+2h+j,\ i-r-2h+j),
\end{equation}
ignoring $g$ on ten-vectors. Let $\gamma'$ consist of the entries of $\gamma$
at $a,b,c,m,l,i$, in that order. On $g=0$ we have
$\gamma\cdot\mathbf z=\gamma'\cdot\pi\mathbf z$. More precisely,
\begin{equation}\label{eq:separation}
 |\gamma\cdot\mathbf a|\ge
 \begin{cases}
 10^{-20}\|\mathbf a\|_\infty^{-5},&\mathbf a\in\ZZ^9\times\{0\},\\
 10^{-27}\|\mathbf a\|_\infty^{-5},&\mathbf a\in(\tfrac1{12}\ZZ)^9\times\{0\}
 \end{cases}
 \qquad(\pi\mathbf a\ne0).
\end{equation}

The sextic $P$ is irreducible modulo five, as division by the $155$ monic
polynomials of degrees one to three shows. Sign changes in
\[
 (-142,-141),\quad(-2,-1),\quad(-1,0),\quad(0,1),\quad(2,3),
 \quad(t_-,t_+)
\]
give six real roots (\texttt{geometry.py}). Interpolate the first nine entries
of $D_1(t)\nabla(F_W-F_B)(\mathbf v(t))$ at $7,\ldots,13$ (degree at most six)
and reduce modulo $P$. The coefficient rows in $1,t,\ldots,t^5$ are integral.
Those at $a,b,c,m,l,i$ have determinant $-55830044015198208$ and form a basis
of $\mathbb Q(t_*)$ over $\mathbb Q$. In this basis any combination of the
nine rows has coordinates~\eqref{eq:pi} applied to its coefficients. The
lattice they generate is closed under multiplication by $t_*$. The script
\texttt{projection.py} verifies these identities and the six integral
decompositions.

For integral $\mathbf a$ with $\pi\mathbf a\ne0$ the corresponding combination
$\alpha'$ is nonzero. In the power basis, multiplication by $\alpha'$ has
columns $\alpha',t\alpha',\ldots,t^5\alpha'$ in this lattice. Its determinant
has magnitude at least $55830044015198208$. By a Vandermonde change of basis
it is the product over the six roots. At the first five, the sums of absolute
row evaluations are bounded respectively by $2\cdot10^{15},10^6,1,5000,80000$.
Bisection to width $10^{-16}$ and interval Horner evaluation certify these
bounds. The last factor is $D_1(t_*)\gamma\cdot\mathbf a$, with
$0<D_1(t_*)<3\cdot10^6$. Division proves the first bound
in~\eqref{eq:separation}. Apply it to $12\mathbf a$ for the second. The first
coordinate records the residue modulo twelve,
\begin{equation}\label{eq:mark}
 (\pi\mathbf z)_1\equiv-13n/12-1/2\pmod1 \qquad(\mathbf z\in\mathcal Z_n).
\end{equation}
In particular, equal projections force equal residues.

\subsection{Rounding six coordinates}
We use Lenstra--Lenstra--Lov\'asz reduction~\cite{LLL} with parameter $3/4$ in
fixed rank $d$. In a reduced basis the Gram--Schmidt coefficients have
magnitude at most $1/2$, the orthogonal lengths $l_i$ satisfy
$l_{i+1}^2\ge l_i^2/2$, and $\prod_i l_i$ is the covolume. If the shortest
length is $\gg L$ and the covolume is $O(L^d)$, the first bound propagates
from $l_1$ to all $l_i$. Thus every $l_i$ and every basis length is $O(L)$.
Nearest-plane rounding~\cite{Babai} subtracts integer multiples in reverse
basis order, leaving error at most $l_i/2$ in each orthogonal direction. Every
point in the span is therefore within $O(L)$ of the lattice. For real bases
approximate by rational ones. Sufficiently close Gram matrices compare within
a factor two in quadratic form order, so the bounds transfer to the original
vectors.

For any odd residue $r$, real target side $s'>0$ and scale $L\ge1$, we claim
there is a $\mathbf z\in\mathcal Z_r$ with
\begin{equation}\label{eq:nearplane}
 \|\mathbf z-\xi\sqrt{s'}\,\mathbf v_*\|_\infty\ll L,\qquad
 |\gamma\cdot(\mathbf z-\xi\sqrt{s'}\,\mathbf v_*)|\ll L^{-5}.
\end{equation}
The coset $\mathcal Z_n$ depends only on $n\bmod12$. For $L\ge10^{12}$ round
the first nine coordinates to their coset and set $g=1/2$, giving error
$\|\mathbf w_0\|_\infty\le1/2$. Round $L^6\gamma'$ and
$-L^6\gamma\cdot\mathbf w_0$ to an integer vector $d$ and integer $b'$. By
\texttt{ranges.py}, $\|\gamma\|_\infty<4$ and $\gamma'_1<-1/2$, so
\[
  L^6/4\le\|d\|_2,\qquad\sqrt{1+\|d\|_2^2}\le11L^6,\qquad
  |b'|\le21L^6 .
\]
In the lattice $(a,d\cdot a)$, $a\in\ZZ^6$, a vector of nonzero
length $t$ satisfies
\[
 10^{-20} L^6/t^5\le L^6|\gamma'\cdot a|
 \le |d\cdot a|+\tfrac12\|a\|_1\le4t
\]
by~\eqref{eq:separation} on the six active coordinates. Thus $t\ge L/3000$.
The Gram determinant is $1+\|d\|_2^2$. In a reduced basis $l_i\ge L/18000$,
hence $l_i\le11\cdot18000^5L<3\cdot10^{22}L$. Taking first coordinates
$b'd/\|d\|_2^2$ places $(0,b')$ within $84$ of the span. Nearest-plane
rounding leaves error at most $10^{23}L$. Add the resulting $a$ in the active
coordinates. Allowing for rounding $d,b'$ gives bounds $2\cdot10^{23}L$ and
$5\cdot10^{23}L^{-5}$ in~\eqref{eq:nearplane}. For bounded $L$ the initial
rounding suffices with larger absolute constants.

To balance the quadratic cost $L^2$ against $XL^{-5}$ take $L=Q=n^{1/14}$, so
$X=Q^7$. For odd $n\ge10^{168}$ use $s'=n$, $r=n\bmod12$. Then $Q\ge10^{12}$
and~\eqref{eq:ray-tolerance} holds. With ordinary steps the constant
corrections in~\eqref{eq:target-expansion} have magnitude at most two. Both
counts differ from $T(n)$ by at most
\[
 (5\cdot10^{23}+207(2\cdot10^{23})^2+2)Q^2\le10^{49}Q^2.
\]
No exchange is needed. Since $Q^5\ge10^{60}$, the construction
gives~\eqref{eq:entry} with $h_0=10^{49}Q^2$, establishing the uniform
threshold for Proposition~\ref{prop:program}. Conversely, \eqref{eq:price} at
$t_*$ and, for $\Delta<0$, at $t_*-16/X$ gives $a(n)\le T(n)+171000$, since
$169053+1568\le171000$.

\subsection{Separation of small errors}
Suppose $N\le n\le n'\le2N$ are odd with $E(n),E(n')\le H$,
where $H\ge0$ and $U=H+200000\le10^{-18}N^{1/7}$. Set
$S_0=\sqrt N\,U^{-5/2}$. Then
\begin{equation}\label{eq:cluster}
 n'-n\le10^{-49}S_0\quad\Longrightarrow\quad
 \pi\mathbf z=\pi\mathbf z',\qquad n\equiv n'\bmod12,\qquad
 n'-n\le10^{13}U
\end{equation}
for any corresponding vectors from Lemma~\ref{lem:inverse}. Indeed
$S_0\ge10^{63}U$ ensures~\eqref{eq:entry}. By~\eqref{eq:stationary} and
homogeneity,
\[
 \gamma\cdot(\xi\mathbf v_*)=-1/(6\xi),\qquad 1<1/(6\xi)<2 .
\]
Under the distance hypothesis $X'=\sqrt{n'}$ satisfies
$X'-X\le10^{-49}U^{-5/2}/2$. Thus~\eqref{eq:inverse} gives
$\|\mathbf z'-\mathbf z\|_\infty\le10001\sqrt U$ and
\[
 |\gamma\cdot(\mathbf z'-\mathbf z)|
 \le2(X'-X)+2\cdot10^{12}U/\sqrt N
 <10^{-48}U^{-5/2}.
\]
The difference lies in $(\tfrac1{12}\ZZ)^9\times\{0\}$. Since
$10^{-27}/10001^5>10^{-48}$, equations~\eqref{eq:separation}
and~\eqref{eq:mark} force equal projections and residues. The scalar product
thus vanishes, giving $X'-X\le2\cdot10^{12}U/\sqrt N$. Multiply by $X+X'$ to
obtain~\eqref{eq:cluster}.

For $N=n\ge10^{168}$, take $H=5\cdot10^{-19}N^{1/7}$.
Then $N^{1/7}\ge10^{24}$ and $10^{-49}S_0\ge10^{14}U>10$.
Of the six consecutive odd sizes at most one has error at most $H$.
For the upper bound in~\eqref{eq:frequency} divide $[N,2N]$ into
intervals of length at most $10^{-49}S_0$. The number of eligible
sides is $O((1+N/S_0)U)=O(\sqrt N H^{7/2})$ for $H\ge1$.
If $U>10^{-18}N^{1/7}$ the trivial bound $O(N)$ suffices.

\subsection{Moving the side}
For the reverse bound in~\eqref{eq:frequency} we fix the cuts in displacement
coordinates and vary the side. Fix $r$ and apply \eqref{eq:nearplane} with
$s'\in[N,2N]$, $L=\epsilon\sqrt H\ge1$. Put
\[
 X_0=-6\xi\,\gamma\cdot\mathbf z=\sqrt{s'}+O(L^{-5}),\qquad
 s_0=X_0^2=s'+O(\sqrt N L^{-5}) .
\]
Then $\gamma\cdot(\mathbf z-\xi X_0\mathbf v_*)=0$. For $m\equiv r\bmod12$ in
$[N,2N]$ with $|m-s_0|\le cH$, put
$\mathbf w_m=\mathbf z-\xi\sqrt m\,\mathbf v_*$. Factoring $m-s_0$ gives
\[
 \|\mathbf w_m\|_\infty\ll L+cH/\sqrt N,\qquad
 \sqrt m\,|\gamma\cdot\mathbf w_m|\le2cH .
\]
For large $N$, \eqref{eq:ray-tolerance} holds uniformly for $H\le N^{1/7}$.
Ordinary steps in~\eqref{eq:target-expansion} give loss
$O(1+\epsilon^2 H+cH)$. Choose $\epsilon,c>0$ small and then $H_0$ large to
make this at most $H$ with $cH\ge24$. Every interval of length
$C_1\sqrt N H^{-5/2}$ in $[N,2N]$ contains $\gg H$ eligible sides in the given
class. Indeed take its midpoint for $s'$ and choose $C_1$ to cover the move
and radius, using $H^{7/2}\le\sqrt N$. Disjoint intervals give the lower
bound. Taking $H=H_0$ here and a sufficiently small fixed multiple of
$N^{1/7}$ in the upper bound gives the two limit assertions of
Theorem~\ref{thm:main}.

\section{An exact algorithm in polynomial bit time}\label{sec:solver}

The solver (\texttt{solve.py}) first searches over six projected coordinates
(\texttt{project.py}). Each projection needs only four lifts
(\texttt{normal.py}). On each lift, rounding one offset leaves a
three-dimensional search (\texttt{parity.py}). We prove that both enumeration
trees have bounded size after lattice reduction.

\subsection{Four lifts per projection}
Fix $x\in\pi\zeta(n)+\ZZ^6$ and write $x_*=\xi X\pi\mathbf v_*$. Let $\iota x$
insert the six entries at $a,b,c,m,l,i$ in a ten-vector, zero elsewhere. Since
$\pi\iota x=x$, one lift is $\mathbf z=(\zeta(n),1/2)+\iota(x-\pi\zeta(n))$.
All lifts in $\mathcal Z_n$ are $\mathbf z+\sum_{i=1}^3 t_i\mathbf d_i$ for
$t_i\in\ZZ$, with
\begin{equation}\label{eq:kernel}
\begin{aligned}
 \mathbf d_1&=(-1,0,1,0,0,1,1,-2,1,0),\\
 \mathbf d_2&=(0,-1,-1,0,0,0,1,1,0,0),\\
 \mathbf d_3&=(0,0,1,1,0,-1,0,-1,1,0).
\end{aligned}
\end{equation}
Together with the six active unit vectors these form a unimodular basis on
$g=0$. Define
\begin{equation}\label{eq:numerators}
 \begin{pmatrix}a_1\\b_1\\c_1\end{pmatrix}
 =
 \begin{pmatrix}
 0&-8&2&-8&8&-8&-8&2&0&2\\
 1&-1&2&-5&3&-1&-4&-2&0&1\\
 2&8&-4&4&-7&6&3&1&-1&-2
 \end{pmatrix}\mathbf z,\qquad
 \mathbf t^0=(a_1/18,b_1/7,c_1/8).
\end{equation}
For any real lift $\mathbf z$ of $(x,g)$, put
$\mathcal L(x,g)=\mathbf z+\sum_i t_i^0\mathbf d_i$. This is independent of
the lift, since adding $\sum_i t_i\mathbf d_i$ changes the numerators by
$(-18t_1,-7t_2,-8t_3)$. Let $G_W,G_B$ denote $F_W,F_B$ at $\mathcal L$. At
$\mathbf z+\sum_i t_i\mathbf d_i$ we have
\begin{equation}\label{eq:lifts}
 \begin{aligned}
 F_W&=G_W(x,g)-\tfrac92(t_1-t_1^0)^2-\tfrac74(t_2-t_2^0)^2,\\
 F_B&=G_B(x,g)-\tfrac92(t_1-t_1^0)^2-2(t_3-t_3^0)^2 .
 \end{aligned}
\end{equation}
Expansion along the three directions proves these identities
(\texttt{identities.py} tests each against the ten unit vectors).

Fix the parities of $t_2,t_3$. Rounding $t_2^0,t_3^0$ to the nearest integers
of these parities maximises both scores and preserves the offset classes.
Round $t_1^0$ freely. A unit shift in $\mathbf d_1$ changes $S,L,R,K$ by
$(-1,1,1,-1)$, reversing all four signs $\varphi_Z=(-1)^Z/2$. Negating the
offsets preserves their costs. Break ties either way. Each of the four rounded
lifts lies within four of $\mathcal L$ in maximum norm.

\subsection{Three coordinates for four offsets}
For one rounded lift set
\[
 w=\alpha n^2+n/24+3/4+F_W,\qquad b=\alpha n^2-n/24+5/8+F_B .
\]
Use the local parity coordinates
\begin{equation}\label{eq:ternary}
 y=(a,r,k)=(\eta_S-\eta_L,\eta_R,\eta_K)
  \in(\varphi_S-\varphi_L,\varphi_R,\varphi_K)+2\ZZ^3.
\end{equation}
At fixed $y$ the white cost is independent of $\eta_S$. Minimise the black
cost by rounding $(2a+r-k)/4$ to the nearest $\eta_S\in\varphi_S+2\ZZ$. Then
$\epsilon=\eta_S-(2a+r-k)/4$ satisfies $|\epsilon|\le1$. Identifying quadratic
forms with their symmetric matrices (mixed coefficients halved), we obtain
from~\eqref{eq:forms}
\begin{equation}\label{eq:ternaryforms}
 \begin{gathered}
 16A=\operatorname{diag}(4,8,8),\qquad
 16B=\begin{pmatrix}4&-2&2\\-2&3&1\\2&1&-5\end{pmatrix},\\
 W_0=w-A(y),\qquad B_0=b-B(y)-\epsilon^2 .
 \end{gathered}
\end{equation}
To bound the score $\mathcal A(W_0,B_0)$, put $Q^{\rm par}_p=pQ_W+(1-p)Q_B$. Then
\begin{equation}\label{eq:paritydef}
 Q^{\rm par}_p\ge0\quad(847/2000\le p\le1/2),\quad
 Q^{\rm par}_{p_*}\ge I/1000,\qquad Q^{\rm par}_{1/2}\ge I/20 .
\end{equation}
By affine dependence on $p$ it suffices to check positive leading minors after
subtracting the indicated margins at $847/2000$, at $0.425,0.426$ and at
$1/2$, respectively (\texttt{identities.py}).

\paragraph{When the score forces admissibility.}
Assume the size condition in~\eqref{eq:entry}. Within
$\|x-x_*\|_\infty\le100000\sqrt U$ every score at least $T(n)-h_0$ from the
rounded lifts is attainable. Conversely, if the optimum reaches this
threshold, \eqref{eq:inverse} and the row sums of $\pi$ place its projection
within $25000\sqrt U$ of $x_*$.

To prove attainability, note that $\mathcal L(\pi\mathbf v_*,0)=\mathbf v_*$
by~\eqref{eq:stationary} and strict concavity of the weighted sum on the
kernel in~\eqref{eq:lifts}. The maximum absolute row sum of $\mathcal L$ is at
most five. Thus the rounded lift lies within $600000\sqrt U<10^{-5}\xi X$ of
the ray. By~\eqref{eq:ray-tolerance} ordinary steps give legal cuts. Hence
$W_0,B_0$ are integral for all allowed offset classes, since shifting an
offset by two changes the costs by integers. At $g=1/2$ the derivation
of~\eqref{eq:price} requires only the windows. Apply it at $t_*$ to ordinary
steps, whose offset costs have magnitude at most two, to get
\begin{equation}\label{eq:liftprice}
 p_*w+q_* b\le T(n)+169055+0.054\cdot20\cdot600000\sqrt U
                \le T(n)-h_0+1800U.
\end{equation}
By~\eqref{eq:program} both weighted counts at $1/3,1/2$ must reach the
threshold. Interpolating to $p_*$ and using~\eqref{eq:paritydef} gives
$\|\eta\|_2\le1400\sqrt U$ and $0.07|W_0-B_0|\le1800U$, since both endpoints
are more than $0.07$ from $p_*$. As $e\ge140000000U$, the remaining
constraints hold and the exchange realises the score.

\subsection{A pass of the solver}
Compute $t_0\in\ZZ$ with $t_0\le T(n)<t_0+2$, $x_0\in\ZZ^6$ with
$\|x_0-x_*\|_\infty\le1$ and rational $p$ within $1/X$ of $p_*$. Start with
$\ell=\max(1,\fl{n^{1/7}/20})$ and set
\[
 m=t_0-\ell,\qquad h_0=\ell+2,\qquad U=h_0+200000 .
\]
Run a pass only if $X\ge10^9U$. Search for scores at least $m$, raising the
goal to one above each new best score. If none qualifies, double $\ell$ and
repeat the size test. Since $m\ge T(n)-h_0$, the search covers any optimum at
least $m$, and every returned score is attainable. Thus success certifies the
unrestricted optimum even below the uniform threshold. Failure of the size
test leaves the side undecided.

For $n\ge10^{168}$, Section~\ref{sec:spacing} guarantees success by the first
$\ell\ge10^{49}Q^2$, where $Q=n^{1/14}$. This pass satisfies the size test
since $\ell\le2\cdot10^{49}Q^2$ and $Q^5\ge10^{60}$. The number of passes is
therefore uniformly bounded.

\paragraph{Initial enclosures.}
Let $N$ now denote the bit length of $n$, at least $96$ in a pass. The script
\texttt{project.py} brackets $t_*$ by integer sign tests at spacing
$\delta=2^{-N-100}$. Newton steps suggest shorter brackets, but bisection
suffices. Use~\eqref{eq:constants} and recover the six polynomials
$D_1\pi\mathbf v$ at seven nodes. Horner intervals for these polynomials,
$D_1,P'$ and $2D_1\kappa$ have width below $10^{10}\delta$ by summing
$10000i\,7^{i-1}$ for $1\le i\le6$. Their magnitudes are below $10^7$, with
$D_1>2\cdot10^6$ and $P'>2\cdot10^5$ (\texttt{search.py}). Thus the ratio
intervals for $\xi^2,\kappa,\pi\mathbf v$ have width below $10^6\delta$.
Integer square root at spacing $2^{-N}$ encloses $\xi X$. Since $\xi>0.14$,
the interval widths for $T(n)$ and $x_*$ are below
$10^9 n\delta+20\cdot2^{-N}<1/2$. Take the floor of the lower target endpoint,
round a corner of the coordinate enclosure and round the lower price endpoint
to the nearest multiple of $2^{-\fl{(N+3)/2}}$. The program checks the
required bounds directly.

\subsection{Enclosing the six-dimensional search}\label{subsec:six}
On the common real lift define
\begin{equation}\label{eq:envelopes}
 w(x)=\alpha n^2+n/24+3/4+G_W(x,1/2),\qquad
 b(x)=\alpha n^2-n/24+5/8+G_B(x,1/2).
\end{equation}
Put $P_k(x)=kw(x)+(1-k)b(x)$ and $G_k=kG_W+(1-k)G_B$. For
$L=847/2000\le k\le R=1/2$, $P_k$ bounds the score above by~\eqref{eq:lifts}
and~\eqref{eq:paritydef}. At $x_0$ set
\[
 d=w(x_0)-b(x_0),\quad h=\nabla(w-b)(x_0),\qquad
 A_k(u)=-G_k(u,0)+(h\cdot u)^2/n .
\]
At $(x_*,0)$ the leading difference $n/12+G_W-G_B$ vanishes
by~\eqref{eq:stationary}. Its derivatives in $x,g$ are
$X\xi\gamma',X\xi\gamma_{10}$, since both gradients vanish on the kernel
by~\eqref{eq:lifts}. The maximum absolute row sums of $G_B,G_W-G_B$ are at
most $20$, and at $X=1$ all seven derivative entries have magnitude below
$1/2$. Thus
\[
 |d|\le10X,\quad\|h-X\xi\gamma'\|_\infty\le40,\quad
 \|h\|_\infty\le X,\qquad A_k\ge(3/10000)I.
\]
For the last bound replace $h/X$ by
$10^{-6}(-139513,-209134,-376403,230435,-419035,-449664)$.
The leading minors at both endpoints give a lower bound
$4I/10000$. Each vector entry changes by less than $2\cdot10^{-6}$,
so the matrix change has absolute row sums at most $24\cdot10^{-6}$
(\texttt{search.py}).

Write $u=x-x_0$ and retain the constant term in the linearised difference
$s=d+h\cdot u$. With
\[
 c_k=\tfrac12 A_k^{-1}(\nabla P_p(x_0)-2dh/n),\qquad
 C_k=P_p(x_0)-d^2/n+A_k(c_k)
\]
the exact Taylor expansion is
\begin{equation}\label{eq:sixcomplete}
 P_k(x)=C_k-A_k(u-c_k)+(k-p)s+s^2/n.
\end{equation}
Uniformly $c_k=O(1)$ and $C_k=T(n)+O(1)$. At $p_*$ the weighted gradient on
the ray vanishes in the first six coordinates and has last entry $-2\beta X$.
Setting $g=1/2$ and rounding gives $P_{p_*}(x_0)=T(n)+O(1)$ with bounded $x$
gradient. The price change adds $(p-p_*)d$ to the value and $(p-p_*)h$ to the
gradient, both $O(1)$ since $|p-p_*|\le1/X$.

The search box $\|u\|_\infty\le30000\sqrt U$ lies between the two boxes above.
Here $|s|/n\le(10+180000\sqrt U)/X<10^{-6}$. For a score at least $m$,
apply~\eqref{eq:sixcomplete} at $L$ if $s\ge0$ and $R$ otherwise. Then
$-D_-\le s\le D_+$, where
\[
 D_+=\max\left(1,1+\fl{\frac{C_L-m}{p-L-10^{-6}}}\right),\qquad
 D_-=\max\left(1,1+\fl{\frac{C_R-m}{R-p-10^{-6}}}\right).
\]
Use $V=C_p-m+\max(D_-,D_+)^2/n$ and discard the pass if $V<0$.
Otherwise put $a_0=1+\fl{V}$, $t_1=(D_++D_-)/2$ and
$t_2=(D_+-D_-)/2-d$. The price $p$ and the two-sided bound give
\begin{equation}\label{eq:sixbody}
 \frac{A_p(u-c_p)}{a_0}+\frac{(h\cdot u-t_2)^2}{t_1^2}\le2.
\end{equation}
Complete the square and drop the nonnegative minimum. Enumerate the enclosing
ellipsoid on $\pi\zeta(n)+\ZZ^6$, unchanged by the integral shift $x_0$.
Retain the box and both endpoint tests.

We have $D_\pm,a_0=O(Q^2)$ in every pass up to success. In the
metric of~\eqref{eq:sixbody} a nonzero integer vector $v$ of length
$\rho$ satisfies
\[
 \|v\|_\infty\ll\rho Q,\qquad |h\cdot v|\ll\rho Q^2,\qquad
 |\gamma'\cdot v|\ll\rho Q^{-5}.
\]
The last bound uses $X=Q^7$ and the bounded gradient error. By
\eqref{eq:separation}, $\rho\gg1$, as needed for bounded enumeration.

\subsection{A cubic inside the parity search}\label{subsec:cubic}
Fix a rounded lift with base counts $w,b$. Put $d_0=w-b$, $M=A-B$ and
$J_k=B+kM$ as in~\eqref{eq:ternaryforms}. The score is the floor of the
smaller endpoint value
\begin{equation}\label{eq:ternaryscore}
 b+kd_0-J_k(y)-(1-k)\epsilon^2,\qquad k=1/3,1/2.
\end{equation}
For $d_0\le0$ the representative in~\eqref{eq:ternary} scores $b+d_0/2-O(1)$.
Set $m'$ to the larger of this score and the goal. It suffices to exhaust the
bounded ellipsoid $J_{1/2}(y)\le b+d_0/2-m'$.

For $d_0>0$ the optimal continuous bound occurs where $J_p$ becomes singular.
Let $p_0$ be the root of $f(p)=p^3-6p^2+1$ in $(0.42346,0.42347)$. In this
subsection $p$ ranges over this bracket. Let $C_p$ denote the leading
two-by-two block of $J_p$. Put $E_p=p^2-7p-2$ and
\begin{equation}\label{eq:cubic}
 \begin{aligned}
 v&=(-2(p-1)(p+1),(p-2)(p-1),E_p)/E_p,\\
 g&=Mv=(p+1,2-p,2p^2-11p-4)/(2E_p),\qquad a=v^\mathsf T Mv .
 \end{aligned}
\end{equation}
Expansion gives
\[
 \det J_p=-f(p)/64,\qquad \det C_p=-E_p/64,\qquad
 J_pv=(0,0,f(p)/E_p)^\mathsf T .
\]
Thus $J_{p_0}$ is positive semidefinite of rank two. Since
$aE_p^2=p^4-14p^3+36p^2+22p+7$, we have $a>1/2$ and $|g_1|,|g_2|<1/4$
throughout the bracket (\texttt{search.py}). Denote values at $p_0$ by
$v_0,g_0,a_0$. Without flooring or fourth-offset rounding, interpolation
bounds the score by $b+p_0d_0$. At $y_0=\sqrt{d_0/a_0}\,v_0$ both endpoints
attain this bound.

\begin{lemma}[Rounding the offsets]\label{lem:cubic}
On each allowed coset, the maximum score including both roundings is
\[
 b+\min\{p_0d_0,d_0/2\}+O(1+|d_0|^{1/4}).
\]
\end{lemma}
\begin{proof}
Only $d_0>0$ remains. The rational root test gives irreducibility. The three
components of $2E_p g$ have coefficient determinant of magnitude six, so the
field norm as in~\eqref{eq:separation} gives
\begin{equation}\label{eq:cubic-norm}
 |g_0\cdot u|\gg\|u\|_\infty^{-2}\qquad(0\ne u\in\ZZ^3).
\end{equation}
Put $Z=\max(1,d_0^{1/8})$. In the metric with squared norm
$\|u\|_2^2/Z^2+Z^4(g_0\cdot u)^2$, the lattice $2\ZZ^3$ has bounded covolume
(the form has determinant $Z^{-6}+\|g_0\|_2^2$) and shortest length bounded
below by~\eqref{eq:cubic-norm}. Rounding as in Section~\ref{sec:spacing} gives
$y_0+u$ in the prescribed coset with $\|u\|_2\ll Z$ and
$|g_0\cdot u|\ll Z^{-2}$. Now $J_{p_0}(y_0+u)=J_{p_0}(u)=O(Z^2)$ and
\[
 M(y_0+u)-d_0=2\sqrt{d_0/a_0}\,g_0\cdot u+M(u)=O(Z^2).
\]
Both expressions in~\eqref{eq:ternaryscore} are within $O(Z^2)$
of the continuous optimum.
\end{proof}

\paragraph{Enumerating the offsets.}
For $d_0>0$ let $j$ be the bit length of $1+\fl{d_0}$. After $j$ bisections
take the upper endpoint $p$, so $0<p-p_0<10^{-5}2^{-j}$ and $J_p$ is positive
definite. Bars denote the first two components or the leading block. Put
\[
 z=\bar y-\bar v y_3,\qquad \lambda=g\cdot y/a,\qquad
 R_0=\bar M-\bar g\bar g^\mathsf T/a,\qquad \delta=J_p(v).
\]
Then
\[
 J_p(y)=C_p(z)+\delta y_3^2,\qquad M(y)=a\lambda^2+R_0(z) .
\]
At $k=1/3,1/2$ the block $C_p+(k-p)R_0=C_k-(k-p)\bar g\bar g^\mathsf T/a$ is
positive definite by $C_k\ge I/8$, $|k-p|\le1/6$ and the bounds on $g,a$. For
threshold $m'$ put $S=b+pd_0-m'$. Interpolation requires $C_p(z)\le S$ and
$S>0$ since $y\ne0$. Each endpoint in~\eqref{eq:ternaryscore} requires
\[
 (k-p)(a\lambda^2-d_0)+(C_p+(k-p)R_0)(z)+\delta y_3^2\le S .
\]
Thus
\[
 d_0-\frac S{p-1/3}\le a\lambda^2\le d_0+\frac S{1/2-p}.
\]
Clip the lower bound at zero, divide by $a$ and round square roots outwards at
spacing $2^{-j}$. Merge the two intervals for $\lambda$ if they touch. For
each interval of midpoint $t$ and half-width $r$, enumerate
\begin{equation}\label{eq:lenses}
 C_p(z)/S+(\lambda-t)^2/r^2\le2 .
\end{equation}
This ellipsoid is centred at $tv$, since $z(v)=0$ and $\lambda(v)=1$.
Evaluate~\eqref{eq:ternaryscore} exactly on every enumerated point.

Reject goals above $\fl{b+pd_0}$. Otherwise subtract an initial width
$1+\fl{(1+\fl{d_0})^{1/4}/16}$ from this upper bound and take the larger of
the result and the goal for $m'$. Double the width on failure until reaching
the goal. By Lemma~\ref{lem:cubic} and $(p-p_0)d_0=O(1)$, the number of trials
is bounded and $S=O(Z^2)$, where $Z=\max(1,d_0^{1/8})$. Subtracting square
roots gives $r=O(Z^{-2})$ for large $Z$, and enlarging the constant covers
bounded $Z$. A lattice difference $u\ne0$ of length $\rho$
in~\eqref{eq:lenses} satisfies $\|z(u)\|_2\ll\rho Z$ and
$|\lambda(u)|\ll\rho Z^{-2}$. The inverse map is uniformly bounded, so
$\|u\|_2\ll\rho Z$. As $g-g_0=O(Z^{-8})$, $|g_0\cdot u|\ll\rho Z^{-2}$, whence
$\rho\gg1$ by~\eqref{eq:cubic-norm}.

\subsection{Enumeration and bit complexity}
In both metrics the shortest length is bounded below. The same holds for the
Gram--Schmidt lengths of a reduced basis, losing at most a factor $\sqrt2$ per
step. Since the normalised radius is bounded, each conditional interval
contains boundedly many integers. In fixed dimension this bounds the entire
recursion tree.

The recursion in \texttt{ellipsoid.py} searches $o+s\ZZ^d$ about $c$ with
squared radius $r$ in a rational positive definite form $A$. Clear
denominators to obtain $G=qA$. Let $B$ have the reduced basis as rows and
$D_i$ be the Gram determinant in $G$ of its first $i$ rows, with $D_0=1$. For
$0\le i<j<d$ let $\mu_{ji}$ be the Gram--Schmidt coefficient of row $j$ on row
$i$. The adjugate formula gives $U_{ji}=D_{i+1}\mu_{ji}\in\ZZ$. Choose $H>0$ so that
\[
 O=H(B^\mathsf T)^{-1}(c-o)/s,\qquad L=H^2qr/s^2
\]
are integral. Search $x=o+s B^\mathsf T j$ with $j\in\ZZ^d$,
putting $z=Hj-O$. Start with $L_{d-1}=D_dL$. In descending order
of $i$ set
\[
 T_i=D_{i+1}O_i-\sum_{k>i}U_{ki}z_k,\qquad
 (HD_{i+1}j_i-T_i)^2\le D_i L_i,\qquad
 L_{i-1}=\frac{D_i L_i-(HD_{i+1}j_i-T_i)^2}{D_{i+1}}.
\]
Integer square roots give the full closed interval for $j_i$. This is
orthogonal decomposition with squared lengths $D_{i+1}/D_i$. Projecting the
fixed suffix off the first $i$ rows introduces a denominator dividing $D_i$ in
the squared norm, so each residual division is exact. At a leaf the program
checks $L_{-1}+G(B^\mathsf T z)=L$.

All inputs have polynomial bit length by the formulas and bisections above. A
failed Lov\'asz test multiplies the positive integer $\prod_i D_i$ by a factor
below $3/4$, while size reduction preserves it. Hence there are polynomially
many swaps. Each squared orthogonal length is a ratio of prefix determinants
bounded by the initial product. After size reduction each vector has norm at
most a constant times the square root of that product. Unchanged rows are
initial or previously reduced vectors. Since $\det G\ge1$, the reciprocal of
its least eigenvalue is at most a dimensional constant times a fixed power of
its largest absolute entry. Thus coordinates retain polynomial bit length even
during a fixed number of successive reductions.

To initialise the basis the code reduces rounded forms of $G+2^{\max(0,k)}I$
in the current basis, decreasing $k$ in steps of $48$. Scaling down to about
$120$ bits and adding $dI$ preserves positivity because the rounding error has
operator norm below $d$. There are polynomially many stages, each with a bit
limit and fallback to the identity. The final reduction uses $G$ and rechecks
unimodularity, size reduction and the Lov\'asz tests. All exact divisions are
checked. This proves polynomial bit complexity.

\subsection{Reading the placement}\label{subsec:values}
The cuts, offsets and exchanged labels specify the placement. To recount it
independently, \texttt{count.py} splits $x=2a+i$, $y=2b+j$ by parity. After
selecting the parity threshold, replace $2t+r<c$ by $t<\fl{(c-r+1)/2}$ for
integral $c$. Flipping one difference label toggles two consecutive switch
positions in that parity list. Axis intervals give boundedly many rectangles
and the white difference test is a signed sum of prefixes. The number of
points $a,b\ge0$ with $a+b\le s$, $b-a\le d$ is
\[
 \begin{cases}
 (s+1)_+(s+2)_+/2-\fl{(s-d+1)_+^2/4}, & d\ge0,\\
 \fl{(s+d+2)_+^2/4},& d<0 .
 \end{cases}
\]
For $d<0$ sum the row lengths for $b-d\le a\le s-b$. For $d\ge0$ subtract the
opposite strict triangle. Four translated quadrants give the rectangle count.
For black subtract both white diagonal tests and add their intersection. Keep
the first $a(n)$ agreements of each colour in row-major order. Binary searches
on row prefixes and within one row locate any queen by rank in $O(\log n)$
rectangle queries.

\begin{table}[!htb]
\centering
\caption{Exact searches. Point counts include all passes and lifts
before final tests. The last column satisfies $L\le E(n)<L+2$.}\label{tab:answers}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & Passes & Six-dimensional & Ternary & $L$\\
\midrule
$10^{30}+1$ & 2 & 275 & 2 & $1115$\\
$10^{210}+1$ & 1 & 22 & 18 & $39575458490038783150820257534$\\
\bottomrule
\end{tabular}
\end{table}

The replay recomputes both optima and placements in \texttt{code/answers.txt},
compares the records byte for byte and recounts the armies by quadrant sums.
This proves the algorithmic part of Theorem~\ref{thm:solver}.

\paragraph{A second check of the records.}
The script \texttt{records.py} shares the count formulas but bypasses the
recursion and stopping rules. For each recorded value $a$ it recounts the
armies and tests $m=a+1$ for the upper bound. It encloses $T(n)$
independently, checking~\eqref{eq:entry} with $h_0$ equal to the upper
endpoint minus $m$. Values at zero, signed unit vectors and pair sums recover
the quadratics. Positive leading minors certify each minimum.
In~\eqref{eq:sixbody} the check uses unrounded positive rational bounds and
retains the constant term when completing the square.

For any of the resulting ellipsoids $G(y-c)\le r$ on $o+s\ZZ^d$,
take a proposed integer row basis $B$ and check that the vectors
$v_i=B^{-1}e_i$ are integral. Write $y=o+sB^\mathsf T j$. Then
\[
 \left(sj_i-v_i^\mathsf T(c-o)\right)^2
 \le r\,v_i^\mathsf T G^{-1} v_i
\]
by Cauchy--Schwarz. Testing the entire Cartesian product of the integer
intervals covers the ellipsoid for any such basis. For Table~\ref{tab:answers}
the two products contain $1152$ and $216$ tuples respectively. In each case
one projection passes both endpoint tests. All four lifts have $d_0>0$. The
three residuals in~\eqref{eq:numerators} check rounding, and $h+r,h+j$ modulo
two distinguish parities since they change by $t_2,t_3$ respectively. With
$192$ cubic bisections and $192$ binary places for square roots, the boxes
for~\eqref{eq:lenses} contain zero and $16$ triples respectively. For every
triple both adjacent roundings of $\eta_S$ fall short of $m$.

\section{Peak height and uniqueness}\label{sec:peaks}

Henceforth $p=p_*$ and $q=1-p$. To count placements we must keep their
\emph{original} packed data, before rounding the lifts. The deficit has three
main contributions, a transverse quadratic, a discrete cost for lifts and
offsets, and a penalty for balancing the armies. A small radial correction remains.

\subsection{The transverse quadratic}
For $x=\pi\mathbf z$ write $y=(x,g)$. Using the matrices of the real lift
forms from Section~\ref{sec:solver}, put
\[
 M=G_B-G_W,\qquad J=-pG_W-qG_B,\qquad V=(\xi\pi\mathbf v_*,0),
 \qquad\phi=12MV .
\]
Let $e_7$ be the last unit vector. From now on $s=\phi^\mathsf T y$ denotes
the radial coordinate. Equations~\eqref{eq:stationary} and~\eqref{eq:lifts} give
\begin{equation}\label{eq:peakray}
 JV=\beta e_7,\qquad M(V)=1/12,\qquad
 s=\phi^\mathsf T y=-6\xi\,\gamma\cdot\mathbf z,\qquad
 \phi^\mathsf T V=1 ,
\end{equation}
Indeed $\xi\mathbf v_*$ is the common real lift at $V$ and both gradients
vanish on the kernel.

Use $V_{i:j}$ for entries $i$ through $j$. Since $0.54<V_6<0.55$, we can take
$\vartheta=V_{1:5}/V_6$ and $\mathcal P x=x_{1:5}-\vartheta x_6$. Set
$L(z,g)=(I-V\phi^\mathsf T)(z,0,g)$. At $g=1/2$,
\begin{equation}\label{eq:split}
 w=y-sV=L(\mathcal P x,g),\qquad
 M(y)=s^2/12+M(w),\qquad J(y)=\beta s+J(w).
\end{equation}
Completing the square in the five transverse coordinates gives
\begin{equation}\label{eq:transverse}
 \begin{aligned}
 L^\mathsf T J L&=\begin{pmatrix}C&u\\u^\mathsf T&f\end{pmatrix},
 & z_0&=-C^{-1}u/2,& m_0&=f/4-C(z_0),\\
 \mathcal E&=C(\mathcal P x-z_0),
 & J(w)&=m_0+\mathcal E,& C&>I/100 .
 \end{aligned}
\end{equation}
Also $|M(w)|\le14\mathcal E+1$, $\|V\|_\infty,\|z_0\|_\infty<1$, and all
entries of $L$ have magnitude below two. The script \texttt{transverse.py}
checks these bounds by outward rational intervals and positive pivots, testing
both signs of $14C(v)+1\pm M(L(z_0+v,1/2))$ after homogenisation in $(v,1)$.

\subsection{The least discrete cost}
By~\eqref{eq:lifts}, the undivided numerators of~\eqref{eq:numerators} give
the following losses from the real counts~\eqref{eq:envelopes},
\begin{equation}\label{eq:discrete}
 \begin{aligned}
 U_W&=a_1^2/72+b_1^2/28+Q_W(\eta),&
 U_B&=a_1^2/72+c_1^2/32+Q_B(\eta),\\
 \mathcal U&=pU_W+qU_B,& \delta&=U_W-U_B .
 \end{aligned}
\end{equation}
Define the minimum cost and peak height by
\begin{equation}\label{eq:height}
 \ell_*=\frac1{72}+\frac p{28}+\frac{45p-19}4,\qquad
 \boxed{\mathcal C=\frac58+\frac p8-m_0-\ell_*}.
\end{equation}
Here $0.062<\ell_*<0.063$. For $k=W_0-B_0$ put $d_k=\min(\fl{k/2},\fl{k/3})$
and $\rho(k)=pk-d_k$. Then $\mathcal A(W_0,B_0)=B_0+d_k$. Substitution gives
\begin{equation}\label{eq:peakid}
\begin{aligned}
 k&=(n-s^2)/12+1/8-M(w)-\delta,\\
 T(n)+\mathcal C-\mathcal A(W_0,B_0)
    &=\mathcal E+\mathcal U+\rho(k)-\ell_*+\beta(s-X).
\end{aligned}
\end{equation}

\begin{lemma}[Eight classes]\label{lem:eight}
We have $\mathcal U\ge\ell_*$. Equality holds precisely at
\begin{equation}\label{eq:winners}
 (a_1,b_1,c_1)=(\pm1,\pm1,0),\qquad \eta=\pm(3,1,1,-7)/2
\end{equation}
with independent signs. In each odd residue these eight choices occupy
distinct translates of one index-$2016$ sublattice in the projected
coordinates. Each projection there fixes a unique minimising lift and offset
vector. Every other choice costs at least $\ell_*+7/200$.
\end{lemma}
\begin{proof}
At $\mathbf z=(\zeta(n),1/2)$ the triple is
$(7n+6,(7n+1)/2,-3n-1)$ and $S=(7n+1)/2$ is the only nonzero
raw cut. Substitution of arbitrary integer changes gives
\[
 a_1\equiv1,\qquad b_1\equiv S+L,\qquad c_1\equiv R+K\pmod2 .
\]
At fixed displacements increasing $n$ by twelve shifts the raw cuts by
$(6,3,6,9,12,-4,0,0,0,4)$ in the order of~\eqref{eq:ordered}, preserving all
four offset classes.

By~\eqref{eq:kernel}--\eqref{eq:numerators} each projection has a unique lift
with $a_1\in\{-7,-5,\ldots,9\}$, $-3\le b_1\le3$, $-3\le c_1\le4$. Label it by
the triple and the bits $S,R\bmod2$. To change the triple by $(2a,b,c)$ add
\[
 (b-2a,0,a,0,0,0,0,0,2b-8a-c,0).
\]
From each unit vector in the free coordinates $a,c,m,l,r,i$ subtract this
correction for its effect on the triple. The resulting vectors form a basis of
changes fixing the triple, being the identity on the free coordinates with the
remaining three determined. Only the fourth and fifth flip $S$ and $R$
respectively. Doubling these two fixes both bits. The projected determinant
has magnitude $2016$, accounting for all $9\cdot7\cdot8\cdot4$ labels.

By~\eqref{eq:paritydef} an offset of magnitude at least ten costs at least
$1/10>\ell_*+7/200$. For each of the remaining $20^4$ vectors of odd
half-integers, parity fixes the least possible numerator squares. The
comparisons in~\eqref{eq:discrete} are affine in $p$, so \texttt{labels.py}
tests $10^8p=42522410,42522411$. At both minimising offsets it also tests the
next increases $8,8,4$ in the three squares. This gives~\eqref{eq:winners} and
a gap of at least $113712541/3200000000$. Opposite offset signs give distinct
raw phases. At equality $(Q_W,Q_B)=(13/2,-19/4)$ and $\delta=79/7$.
\end{proof}

\subsection{Isolation of a peak}
Fix odd $n\ge4\cdot10^{28}$. If $a(n)<T(n)$, then $D(n)>1/32$. Otherwise
apply~\eqref{eq:entry} with $h_0=0$ to any optimum. Lemma~\ref{lem:inverse}
gives $X|s-X|\le2\cdot10^{17}$, hence $s>0$, and
Proposition~\ref{prop:program} gives $\mathcal A(W_0,B_0)=a(n)$.

Put $A'=\mathcal E+\mathcal U+\rho(k)$. The two floors give
$\rho(k)\ge0.07|k|$. Also $|\delta|\le600\mathcal U$, since
$\mathcal U+(\lambda-p)\delta\ge0$ by~\eqref{eq:paritydef} at
$\lambda=847/2000,1/2$, both more than $1/600$ from $p$.
Thus~\eqref{eq:peakid} and $\beta<0.008$ give
\begin{equation}\label{eq:radial}
 |n-s^2|\le7200 A'+14,\qquad X\beta|s-X|\le58 A'+1 .
\end{equation}
If $D(n)\le h$ with $h\ge0$, then $A'\le h+0.063+(58 A'+1)/X$, so
$A'\le2h+0.064$. For $h=0$, $\mathcal U\ge\ell_*$ gives $D(n)\ge-5/X$. For
$h=1/32$, $A'<0.127$ and hence $A'-\ell_*\le h+(58 A'+1)/X<0.032$.
Lemma~\ref{lem:eight} forces \eqref{eq:winners}, $k=0$ and $\mathcal E<0.032$.
In particular
\begin{equation}\label{eq:isolated}
 0<n-s^2=12(-1/8+M(w)+79/7)<160
\end{equation}
since $|M(w)|<2$.

Suppose two such projections differ by $d\in\ZZ^6$. Write $J_6$ for the
leading six-by-six block of $J$ and $\phi'=\phi_{1:6}$. Then
\[
 |(\phi')^\mathsf T d|<10^{-12},\qquad
 J_6(d)<0.128,\qquad \|d\|_\infty\le60 .
\]
The first bound follows from~\eqref{eq:isolated}, the second from
$J_6(d)=C(\mathcal P d)$ and the parallelogram identity. For the third
subtract $sV+w$ at the two points, using $\|\mathcal P x-z_0\|_\infty<2$.

Round $J_6,\phi'$ down to multiples of $10^{-12}$, giving $J',f'$.
The form $J'+10^6 f'f'^\mathsf T$ takes value below $0.13$ on
$d$, allowing errors $360^2/10^{12}$ and $10^6(361/10^{12})^2$.
The six rows \texttt{SHORT} in \texttt{transverse.py} form a
unimodular basis whose successive Gram determinant ratios for
this rational form are all above $9/5$. The last nonzero integer
coefficient would give squared length above $9/5$. Hence $d=0$.

The projection fixes the packed cuts and offsets. Since $W_0=B_0=a(n)$, both
increments in~\eqref{eq:surplus} are nonnegative, forcing $a'=c'=i'=0$. Thus
all agreements are occupied and the placement is unique in this orientation.
Any additional peaceable queen would give a completion with an extra
agreement, impossible since the exterior choices preserve agreements. Both
armies are therefore saturated.

Every axis is occupied, and the switch counts distinguish rows from columns.
By the endpoint colours a symmetry fixing the placement either fixes both axes
and colours or reverses both axes and exchanges colours. The latter requires
$H=n-H$, impossible for odd $n$. Thus the orbit has exactly $16$ labelled
placements.

\subsection{Realising and counting peaks}
Conversely take a minimising projection in an odd class $r$ with
$\mathcal E\le0.032$ and $s$ large and positive. Its lift differs from
$\xi s\mathbf v_*$ by $O(1)$ since $w$ and the numerators are bounded and
$\mathcal L$ is linear. Choose $m'\equiv r\bmod12$ within six of $s^2$.
By~\eqref{eq:ray-tolerance} the cuts are legal and the counts integral. At
fixed displacements and offsets, passing to $m=m'+12j$ shifts the counts by
\begin{equation}\label{eq:shift}
 \alpha(m^2-m'^2)+j/2,\qquad \alpha(m^2-m'^2)-j/2 .
\end{equation}
Both shifts are integral. Their difference is $j$, so if $k$ is the imbalance
$W_0-B_0$ at $m'$, the unique balancing shift is $j=-k$.
Now~\eqref{eq:isolated} gives $0<m-s^2<160$, so the cuts remain legal at $m$.
Filling all agreements gives each army size
\begin{equation}\label{eq:realize}
 T(m)+\mathcal C-\mathcal E+\beta(\sqrt m-s).
\end{equation}
This integer lies less than one below the upper bound, hence is optimal. Two
such projections at the same $m$ coincide by the isolation argument, which
needs only $J_6(d)\le0.128$ when $\mathcal E\le0.032$.

\begin{proposition}[Frequency of peaks]\label{prop:peakcount}
In each odd residue modulo twelve, uniformly for $0\le h\le1/32$,
the number of $n$ in $[N,2N]$ with $D(n)\le h$ is
\begin{equation}\label{eq:peakcount}
 \frac{(\sqrt2-1)V_6}{252}\,
 \frac{8\pi^2}{15\sqrt{\det C}}\,\sqrt N\,h^{5/2}
 +O\!\left(1+(\sqrt N\,h^{5/2})^{5/6}\right).
\end{equation}
\end{proposition}
\begin{proof}
The entries of $(\vartheta,1)$ form a basis of $\mathbb Q(t_*)$ over
$\mathbb Q$. The factor $\xi$ cancels in the ratios. Independence follows
because the first six entries of $MV$ are $-\xi\gamma'/2$
by~\eqref{eq:peakray}, and $M$ is rational. Clearing a fixed denominator and
taking the field norm gives
\[
 |u\cdot(\vartheta,1)|\gg\|u\|_\infty^{-5}\qquad(0\ne u\in\ZZ^6).
\]
For $0\ne d\in\ZZ^6$ put $H=\|d\|_\infty$, $E=\|\mathcal P d\|_\infty$. We
claim $HE^5\gg1$. Only $E<H/2$ needs proof, when $|d_6|\gg H$. With
$L=\ce{4H^{1/5}}$, vectors in $\{0,\ldots,L\}^6$ have at most $12LH+1$ dot
products with $d$. Two coincide, giving a nonzero difference $u$ with
$L^{-5}\ll|u\cdot(\vartheta,1)|\ll LE/H$.

Put $X_0=\sqrt N$. In one minimising translate count points with
$s\in[X_0,\sqrt2 X_0]$ and $\mathcal E\le R^2$, $0<R\le1$. Scale
$(\mathcal P x-z_0,s)$ by $(1/R,1/X_0)$ and put $B=X_0R^5$. The inverse map
from unscaled $(\mathcal P x,s)$ to $x$ has absolute Jacobian $V_6$, since its
last column is $V_{1:6}$ and the others are unit vectors modulo that column.
Thus the scaled covolume is $2016/(V_6 B)$. A nonzero vector of scaled length
$l$ has $H\ll lX_0$, $E\ll lR$, hence $l\gg B^{-1/6}$.
Section~\ref{sec:spacing} gives a basis of lengths $O(B^{-1/6})$.

For $B\ge1$ the centred fundamental cells at the counted points cover the
fixed cylinder up to a boundary layer of thickness $O(B^{-1/6})$ on either
side. Expanding and contracting the ellipsoid and interval gives volume
$O(B^{-1/6})$ for this layer. For $B<1$ separation gives $O(1)$ points. Thus
one translate contributes
\[
 \frac{V_6}{2016}\frac{8\pi^2}{15\sqrt{\det C}}\,
    (\sqrt2-1)X_0 R^5+O(1+B^{5/6}),
\]
using the volume of the unit five-ball.

By~\eqref{eq:isolated} and~\eqref{eq:realize}, for large $N$ we can bracket
the count by moving both ends in or out by $200/X_0$ and taking
$R^2=h\mp2/X_0$, with lower count zero for $h\le2/X_0$. The same boundary
estimate applies and the main term changes by $O(1)$. Multiply by eight to
obtain~\eqref{eq:peakcount}.
\end{proof}

Taking fixed $h>0$ arbitrarily small proves the sharp upper limit in
Theorem~\ref{thm:peaks}. For $h=cN^{-1/5}$ with $c$ sufficiently large, the
main term dominates the error. Thus the dyadic minimum is at most $cN^{-1/5}$.

\subsection{Closest approach}
For the converse we use Schmidt's Subspace Theorem~\cite{Schmidt} in the form
of~\cite[Theorem~2.2]{Bilu}. We claim that for each $\epsilon>0$ all
sufficiently large odd $n$ satisfy
\begin{equation}\label{eq:schmidt}
 D(n)\ge n^{-1/5-\epsilon}.
\end{equation}
Take $0<\epsilon<1/10$. Along an unbounded sequence violating
\eqref{eq:schmidt}, equations~\eqref{eq:peakid} and~\eqref{eq:isolated} give
$\|\mathcal P x-z_0\|_\infty\ll X^{-1/5-\epsilon}$ and $x/X\to V_{1:6}$. At
the integer point $(12x,1)$ evaluate the seven independent algebraic linear forms
\[
 U_i-\vartheta_i U_6-12z_{0,i}U_7\quad(1\le i\le5),\qquad U_6,\quad U_7 .
\]
The product of absolute values is $O(X^{-5\epsilon})$ and the height is
comparable to $X$. The theorem confines the points to finitely many proper
rational subspaces. A nonzero rational relation therefore holds on an
unbounded subsequence. Divide by $X$ and pass to the limit. The basis property
forces the first six coefficients to vanish, and the last coordinate is one, a
contradiction. This proves \eqref{eq:schmidt} with ineffective threshold and
completes Theorem~\ref{thm:peaks}.

\subsection{The aggressor gap on neighbouring sides}\label{subsec:shifts}
When $D(n)\le1/32$, the peak displacements also determine the optima at eight
neighbouring sides in the same class (Figure~\ref{fig:peaks}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\footnotesize,text=pqInk,>=Stealth,
  rule/.style={draw=pqInk,line width=.45pt},
  head/.style={font=\footnotesize\bfseries,anchor=west,inner sep=0pt},
  grid/.style={draw=pqInk!24,line width=.3pt}]
  \node[head] at (0,5.38) {A\quad Loss on the seventh-root scale};
  \node[head] at (8.05,5.38) {B\quad Nine sides at a peak};
  \draw[pqInk!30] (7.62,.02)--(7.62,5.52);
  \begin{scope}[shift={(3.98,1.18)},x=.049cm,y=.066cm]
    \node at (0,56.2) {$D(m)/m^{1/7}$};
    \foreach \v/\lab in {0/0,10/.01,20/.02,30/.03,40/.04,50/.05}{
      \draw[grid] (-60,\v)--(60,\v);
      \node[left] at (-60,\v) {$\lab$};
    }
    \draw[pqAmber,densely dashed,line width=.6pt] (-60,15.625)--(60,15.625);
    \node[above,pqAmber,inner sep=1pt] at (42,15.625) {$1/64$};
    \draw[rule] (-60,50)--(-60,0)--(60,0);
    \draw[pqTeal!58,line width=.37pt] plot coordinates {\oddLossPoints};
    \draw[only marks,mark=*,mark size=.87pt,pqTeal!90!black] plot coordinates {\oddLossPoints};
    \fill[pqAmber] (0,0) circle[radius=1.9pt];
    \foreach \i in {-60,-40,-20,0,20,40,60}
      \node[below] at (\i,-.8) {$\i$};
    \node at (0,-13.4) {$m=n_0+12\cdot18\,892\,i$};
  \end{scope}
  \begin{scope}[shift={(11.85,2.09)},x=.645cm,y=3.58cm]
    \node at (0,.781) {$a(m)-T(m)$};
    \foreach \v/\lab in {-.2/{-.2},0/0,.2/.2,.4/.4,.6/.6}{
      \draw[grid] (-4.35,\v)--(4.35,\v);
      \node[left] at (-4.35,\v) {$\lab$};
    }
    \draw[pqAmber,densely dashed,line width=.6pt] (-4.35,\oddCeiling)--(4.35,\oddCeiling);
    \node[right,pqAmber,inner sep=1pt] at (4.35,\oddCeiling) {$\mathcal C$};
    \draw[rule] (-4.35,.65)--(-4.35,-.26)--(4.35,-.26);
    \draw[pqTeal!64,line width=.55pt] plot coordinates {\oddPeakPoints};
    \draw[only marks,mark=*,mark size=1.6pt,pqTeal!90!black] plot coordinates {\oddPeakPoints};
    \fill[pqAmber] (0,\oddCentre) circle[radius=2pt];
    \foreach \j/\gap in {-4/0,-3/1,-2/0,-1/1,0/0,1/1,2/2,3/0,4/1}{
      \node at (\j,-.337) {$\j$};
      \node[pqAmber] at (\j,-.457) {$\gap$};
    }
    \node[left] at (-4.35,-.337) {$j$};
    \node[left,pqAmber] at (-4.35,-.457) {gap};
    \node at (0,-.585) {$m=n_0+12j$};
  \end{scope}
\end{tikzpicture}
\caption{Two scales at $n_0=859068439958475640268717580253$.
Each dot uses an exact optimum. Lines join samples for readability.
A samples $-60\le i\le60$ and marks the threshold from
Theorem~\ref{thm:oscillation}. B magnifies the highlighted side,
reverses the loss axis and gives the maximum aggressor gap below each point.
At the centre the height is within $0.000002738$ of $\mathcal C$.}
\label{fig:peaks}
\end{figure}

\begin{proposition}[Nine consecutive sides in one class]\label{prop:nine}
Let $n\ge5\cdot10^{28}$ be odd with $D(n)\le1/32$. For
$-4\le j\le4$ put $m=n+12j$ and $\Delta_j=\alpha(m^2-n^2)$.
Then
\begin{equation}\label{eq:nine}
 a(m)=a(n)+\Delta_j-j/2+d_j,\qquad
 b(m)-a(m)=
 \begin{cases}
 (-j)\bmod2,&j\le0,\\
 j\bmod3,&j>0 .
 \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
Keep the balanced peak displacements and offsets. The raw shifts preserve the
offset classes and~\eqref{eq:shift} gives difference $j$. Only the $n/100$
bounds and raw end constraints change, and they hold by~\eqref{eq:near} and
$|m-n|\le48$. Since $20|j|\le e$, the exchange attains the proposed value with
the displayed surplus $\sigma_j$.

Since $12c_*=1/2-p$, the deficit from $T(m)+\mathcal C$ is
$D(n)+\rho(j)-\beta(\sqrt m-\sqrt n)$. At both endpoints of
$10^8p\in[42522410,42522411]$, \texttt{witness.py} checks for all nine $j$ that
\[
 1/32+\rho(j)+1/1000<\min(1,(\sigma_j+1)p).
\]
Both comparisons are affine in $p$. Even with $121/\sqrt m$ added,
$\beta|\sqrt m-\sqrt n|$ is below $1/1000$. Hence $D(m)\ge-5/\sqrt m$ and
integrality prove the value.

For any armies with smaller size $a(m)$ and surplus $s'$, apply
\eqref{eq:entry} with $h_0=1$ since $D(m)<1$. Then $s>0$ by~\eqref{eq:inverse}
and~\eqref{eq:radial} gives $A'\le2+0.064$, so
$\beta|s-\sqrt m|\le121/\sqrt m$. Whichever colour is larger,
\[
 a(m)+ps'\le pW+qB\le pW_0+qB_0
             \le T(m)+\mathcal C+121/\sqrt m .
\]
Here the first upper bound uses~\eqref{eq:surplus}, the second
\eqref{eq:peakid} with $\mathcal U\ge\ell_*$. Hence $s'<\sigma_j+1$.
\end{proof}

Proposition~\ref{prop:peakcount} gives infinitely many such peaks in every odd
class. Taking $j=0,1,2$ gives all three gaps and completes
Theorem~\ref{thm:solver}.

Earlier sides admit a longer formula. Its transition at the seventh step comes
from changing the last offset.

\begin{proposition}[Earlier sides]\label{prop:earlier}
Suppose $n\ge10^{168}$ is odd and $D(n)\le1/32$. For integers
$0\le j\le10^{-19}n^{1/7}$ put $m=n-12j$ and
$t=2a(n)+2\alpha(m^2-n^2)$. Then $t$ is an integer of parity $j$ and
\[
 a(m)=\fl{\frac{t+[j\ge8]}{2}},\qquad
 b(m)-a(m)=
 \begin{cases}
 2,&j=7,\\
 (j+[j\ge8])\bmod2,&j\ne7 .
 \end{cases}
\]
\end{proposition}
\begin{proof}
By~\eqref{eq:shift} the peak data give $((t-j)/2,(t+j)/2)$ at $m$, proving the
parity assertion. Replacing $\pm(3,1,1,-7)/2$ by $\pm(3,1,1,-3)/2$ preserves
the offset classes and changes the counts by $(5,-4)$. Both choices allow
exchange since $20(j+9)\le e$ and \eqref{eq:near}
ensures~\eqref{eq:ray-tolerance} at $m$. Use the first through $j=6$ and the
second thereafter. Exchanging at $J$ when needed attains the proposed values
and surpluses.

Even before the exchange the first choice gives
\[
 E(m)\le D(n)-\mathcal C+(1/2+12c_*)j+\beta(\sqrt n-\sqrt m)
 \le j .
\]
Apply~\eqref{eq:cluster} with $N=n/2$, $H=j$. Since
$U\le3\cdot10^{-19}n^{1/7}\le10^{-18}N^{1/7}$ and $12j\le10^{14}U$, every
optimum at $m$ has the peak projection. There the real counts sum to
$t+2/72+1/28+13/2-19/4<t+2$. The total discrete cost is nonnegative
by~\eqref{eq:paritydef}, so $W_0+B_0\le t+1$.

At equality $l=W_0-B_0+j$ is odd. Relative to the first choice the weighted
cost increases by $(1/2-p)l-1/2$, at least $7/200$ by uniqueness in
Lemma~\ref{lem:eight}. Hence $l\ge9$ and $W_0-B_0\ge9-j$. For odd $j\le7$ this
positive difference precludes $(t+1)/2$ by the second floor
in~\eqref{eq:program}. Otherwise the sum bound already proves the value. For
$j\le6$ a total of $t+1$ would force $c'=i'=0$ in~\eqref{eq:surplus}, giving
$B\le B_0\le(t-2)/2$, below the optimum. For $j\ge7$ the total bound $t+1$
suffices for the stated gap.
\end{proof}

\section{Oscillations at the seventh-root scale}\label{sec:law}

At the peak we counted points in a thin cylinder about the ray. At scale
$n^{1/7}$ the admissible interval for the radial coordinate $s$ is comparable
in length to the spacing of its values. The shape of the lattice now matters.
We reduce the frequency question to whether translates of a fixed region pack
or overlap.

\subsection{A minimum over a translated lattice}
Retain~\eqref{eq:peakray}--\eqref{eq:transverse}. Put $Q=n^{1/14}$,
$F_n=D(n)/Q^2$ and write $C=R^\mathsf T R$, leaving an orthogonal factor free.
Use Euclidean norms and coordinates
\[
 u=R\mathcal P x/Q,\qquad t=Q^5(s-X),\qquad
 m(u)=M(L(R^{-1}u,0)).
\]
The homogeneous part of the bound on $M(w)$ gives $|m(u)|\le14\|u\|^2$. With
the cubic root $p_0$ of Section~\ref{subsec:cubic} put
\begin{equation}\label{eq:limitcost}
 \begin{gathered}
 a_-=\frac6{p-p_0}\in(3411,3412),\qquad
 a_+=\frac6{1/2-p}\in(80,81),\\
 f(u,t)=\|u\|^2+
 \max\left\{-\frac{t+6m(u)}{a_-},\frac{t+6m(u)}{a_+}\right\}.
 \end{gathered}
\end{equation}

\begin{lemma}[Scaled minimum]\label{lem:model}
Uniformly over the odd residues,
\[
 F_n=\min_{x\in\pi\zeta(n)+\ZZ^6} f(u,t)+O(1/Q).
\]
\end{lemma}
\begin{proof}
At fixed $x$ put $d=w(x)-b(x)$ for the real counts~\eqref{eq:envelopes}. The
lift costs in~\eqref{eq:lifts} are nonnegative and simultaneously bounded for
a rounded lift. Thus Lemma~\ref{lem:cubic} gives the optimal algebraic score
at $x$ as
\begin{equation}\label{eq:tent}
 \min\{b(x)+p_0d,\ b(x)+d/2\}+O(1+|d|^{1/4})
\end{equation}
since the minimum is nondecreasing in both counts. Interpolation gives the
upper bound without error.

On any fixed bounded set of $(u,t)$, write $w'=L(\mathcal P x,1/2)$.
Then $x=x_*+O(Q)$ and
\[
 \frac{d}{Q^2}
 =\frac{(n-s^2)/12+1/8-M(w')}{Q^2}
 =-t/6-m(u)+O(1/Q),
\]
since $X=Q^7$. Also $T(n)+\mathcal C-P_p(x)=\mathcal E-\ell_*+\beta(s-X)$.
Dividing by $Q^2$ gives $\|u\|^2+O(1/Q)$. Subtracting~\eqref{eq:tent} from
$P_p(x)$ contributes the maximum in~\eqref{eq:limitcost} after scaling, up to
$O(1/Q)$. For large $n$ the box test of Section~\ref{sec:solver} with
$h_0=AQ^2$ for sufficiently large fixed $A$ ensures attainability.

A true optimum has bounded $(u,t)$ by Theorem~\ref{thm:main} and
Lemma~\ref{lem:inverse}, since~\eqref{eq:peakray} gives $X|s-X|\ll Q^2$. Thus
the model minimum is bounded too. Compactness of the sublevel sets of $f$
makes the same estimates valid at its minimiser.
\end{proof}

With $\phi'=\phi_{1:6}$ as before, set
\[
 Bx=(R\mathcal P x,(\phi')^\mathsf T x),\qquad
 d_Q=\operatorname{diag}(Q^{-1},\ldots,Q^{-1},Q^5),\qquad
 \Gamma_Q=d_Q B\ZZ^6 .
\]
As in~\eqref{eq:peakcount}, the covolume is $v=|\det B|=\sqrt{\det C}/V_6$.
With $e_6$ the last unit vector, the points $(u,t)$ for $n\equiv r\bmod12$
form the translate
\begin{equation}\label{eq:translated}
 \Gamma_Q+d_Q B\pi\zeta(r)+Q^5(\phi_7/2-X)e_6 .
\end{equation}
The first shift marks one of six rational points in lattice coordinates. The
second moves vertically.

\subsection{Compactness}
Let $A$ represent multiplication by $t_*$ on coefficient columns in the basis
of Section~\ref{sec:spacing}. A subscript $6$ indicates a leading six-by-six
block. Direct multiplication in \texttt{geometry.py} verifies the first three
relations below,
\[
 \det M_6\ne0,\quad A^\mathsf T M_6=M_6 A,\quad
 (M_6-2G_{B,6})A=M_6,\quad
 J_6=\tfrac12 M_6(A^{-1}-I/t_*)=\mathcal P^\mathsf T C\mathcal P .
\]
The formula for $J_6$ follows from $p=(1-1/t_*)/2$ and the homogeneous part
of~\eqref{eq:split}. Thus $V_{1:6}$ is a right eigenvector for $t_*$ with left
eigenvector $\phi'$. On the quotient by this line, $A$ is self-adjoint for
$J_6$. Choose the orthogonal factor in $R$ so that $BAB^{-1}$ is diagonal,
with the six distinct conjugates of $t_*$ on the diagonal.

\begin{lemma}[Compactness]\label{lem:compact}
The positive diagonal group of determinant one modulo the stabiliser of
$B\ZZ^6$ and its six marks is compact.
\end{lemma}
\begin{proof}
For each such diagonal $D$ choose $0\ne x\in\ZZ^6$ with $DBx$ uniformly
bounded. Indeed, integrating over a fundamental cell shows that a cube of
volume greater than $v$ has two points equal modulo $DB\ZZ^6$. The matrix
$E_x=(x,Ax,\ldots,A^5x)$ is nonsingular by irreducibility of $P$. Since
$BAB^{-1}$ is diagonal, $DBE_x$ has bounded entries. Thus the integer
$|\det E_x|$ is bounded. Only finitely many row lattices occur, since one of
index $m$ contains $m\ZZ^6$.

For a fixed representative $z$ of each row lattice write $E_x=U_xE_z$ with
$U_x$ unimodular. Then $U_x$ commutes with $A$ since $AE_x$ and $AE_z$ satisfy
the same companion recurrence on the right. Refine the classes by $U_x\bmod12$
and the signs of the entries of $Bx$, all nonzero by nonsingularity of $BE_x$.
Relative to a representative $y$ of the refined class, $E_x=UE_y$ with
$U\equiv I\bmod12$. Thus $BUB^{-1}$ is positive diagonal, fixes the lattice
and marks, and has determinant one. The diagonal entries $(DBx)_i/(By)_i$ of
$DBUB^{-1}$ are bounded above since only finitely many $y$ occur, hence
bounded away from zero by the determinant. This gives compact representatives.
\end{proof}

\subsection{Averaging along the last coordinate}
For $h\ge0$ let $K_h=\{f\le h\}$. At $\|u\|^2\le h$ its vertical
interval is
\begin{equation}\label{eq:vertical}
 [-a_-(h-\|u\|^2)-6m(u),\ a_+(h-\|u\|^2)-6m(u)].
\end{equation}
Let $G_h(Q)$ be the probability that a uniform translate of $\Gamma_Q$ meets
$K_h$. Integrating the interval length over the five-ball gives the mean
number of hits
\begin{equation}\label{eq:mass}
 \frac{|K_h|}{v}=K h^{7/2},\qquad K=\frac{16\pi^2(a_-+a_+)}{105v},
\end{equation}
This bounds $G_h(Q)$ above, with equality for a packing. Differences of means
bound changes in probability, so $G_h$, extended by zero for $h<0$, is locally
Lipschitz in $h$ uniformly in $Q$. It is also continuous in the diagonal on
the compact quotient. A diagonal near the identity moves points in a bounded
set by a small amount, and $f$ is Lipschitz there. Transporting uniform
measure thus brackets the probability by changing the threshold. A relative
change $\delta$ in $Q$ costs $O_h(|\delta|)$ for $|\delta|\le1/2$.

\begin{proposition}[Local averaging]\label{prop:averaging}
In any odd class modulo twelve, for $N^{1/7}\le L_0\le N$ the proportion of
$N\le n<N+L_0$ with $F_n\le h$ is
\[
 G_h(N^{1/14})+
 O_h\left(N^{-1/14}+\frac{L_0}{N}
              +\left(\frac{N^{1/7}}{L_0}\right)^{1/6}\right).
\]
\end{proposition}
\begin{proof}
Put $Q_0=N^{1/14}$. Applying $d_{Q_0/Q}$ to~\eqref{eq:translated} fixes the
lattice and mark. On bounded sets this scaling and Lemma~\ref{lem:model}
change the threshold by $O_h(L_0/N+N^{-1/14})$. The remaining shift traces a
vertical segment of length $S\asymp L_0/N^{1/7}$ at speed $Q_0^5/(2\sqrt n)$.
It moves by $O(N^{-1/7})$ between samples. Integrating over each step of
twelve with thresholds adjusted by $\pm O_h(N^{-1/7})$ brackets the sample
mean up to $O(1/L_0)$ at the ends. The relative speed variation $O(L_0/N)$
bounds the cost of passing to uniform length.

For $0<\epsilon\le1$, apply $d_\epsilon^{-1}$ to a bounded centred fundamental
cell at $Q_0\epsilon$ (Lemma~\ref{lem:compact}). The resulting cell for
$\Gamma_{Q_0}$ has transverse width $O(\epsilon)$ and vertical width
$O(\epsilon^{-5})$. Shifting the segment by a point of this cell costs
$O_h(\epsilon)$ in threshold transversely and $O(\epsilon^{-5}/S)$ at the ends
vertically. Averaging over the cell gives uniform translate probabilities at
the adjusted thresholds. Take $\epsilon=\min(1,S^{-1/6})$ and use the uniform
Lipschitz bound.
\end{proof}

Partition $[N,2N)$ into intervals of lengths comparable to $N^{4/7}$.
Proposition~\ref{prop:averaging} and the relative-change bound give the full
proportion
\begin{equation}\label{eq:blockmean}
 \int_1^2 G_h((Ny)^{1/14})\,dy+O_h(N^{-1/14}).
\end{equation}
This also holds for all odd sides pooled. Replacing $D$ by $E$ changes the
threshold by $O(N^{-1/7})$. With weights $1/n$ replace $dy$ by $dy/y$ before
normalisation, since the weights vary by a relative $O(N^{-3/7})$ on each piece.

Summing over dyadic blocks reduces logarithmic averages to time averages along
$d_{\exp(t/14)}$, with bounded contribution from the last incomplete block.
These converge to Haar averages on the subgroup closure. Indeed every
subsequential limit is invariant under fixed time shifts, hence by continuity
under the closure. By~\eqref{eq:mass} and the uniform bound on minima from
compactness, the limiting probabilities form a continuous distribution
function. This proves the logarithmic assertion of
Theorem~\ref{thm:oscillation}.

\subsection{A common small tail}
For small $h$ every shape gives a packing. For any diagonal representative $D$
and $0\ne x\in\ZZ^6$,
\begin{equation}\label{eq:prod}
 \left|\prod_{i=1}^6(DBx)_i\right|
   =\frac{v|\det E_x|}{\sqrt{\operatorname{disc} P}}>3\cdot10^{-14}.
\end{equation}
Indeed the determinant of $DBE_x$ factors as the coordinate product
times a Vandermonde determinant. We have
\[
 0.088<v<0.089,\quad \operatorname{disc} P=8013776885148756838031617425408,
 \quad 1024\mid\det E_x .
\]
For the divisibility, the matrix
\[
 U=\frac1{16}\begin{pmatrix}
 1&0&0&0&0&0\\-1&2&0&0&0&0\\-2&0&4&0&0&0\\2&-4&-4&8&0&0\\
 -7&0&-4&0&16&0\\-9&2&4&-8&0&16
 \end{pmatrix}
\]
has determinant $1/1024$ and $E_xU$ is integral on the six unit
vectors. The program \texttt{geometry.py} checks this identity and
computes the discriminant as $\det(\operatorname{tr}A^{i+j})_{0\le i,j<6}$.

By~\eqref{eq:vertical} every point of $K_h$ satisfies
\begin{equation}\label{eq:verticalbound}
 -3412h+3327\|u\|^2\le t\le84h .
\end{equation}
By the arithmetic--geometric mean inequality the absolute coordinate product
of a difference of two points is at most $3500h(4h/5)^{5/2}$. For
$0\le h\le10^{-5}$ this is below~\eqref{eq:prod}, proving packing.
Thus~\eqref{eq:blockmean} and dyadic summation give natural density $Kh^{7/2}$
for $F_n\le h$ within each class. For $h\le10^{-7}$ the comparison survives
division of~\eqref{eq:prod} by $12^6$, so distinct marks cannot both hit the
region under a common translation by~\eqref{eq:mark}.

\subsection{Two different dyadic limits}
Fix $h=1/64$. Rational enclosures in \texttt{geometry.py} give
\[
 \pi^2/v>110,\qquad
 0.0282378638641522<K/2^{21}<0.0282378638641523 .
\]
Successive alternating sums enclose $\pi=16\arctan(1/5)-4\arctan(1/239)$. The
next two comparisons are in \texttt{caps.py}.

\paragraph{Packing for $1\le Q\le1.06$.}
A collision requires $x\in\ZZ^6\setminus\{0\}$ with
\[
 J_6(x)\le (53/200)^2,\qquad |(\phi')^\mathsf T x|\le3500/64
\]
by the transverse diameter and~\eqref{eq:verticalbound}. Use the
unimodular row basis
\[
 \begin{pmatrix}
 0&-1&-1&0&1&0\\
 3&1&-3&3&5&-6\\
 -3&-2&2&-3&-4&7\\
 -1&-1&0&-1&0&3\\
 -5&-3&4&-5&-7&12\\
 11&7&-8&12&16&-27
 \end{pmatrix}.
\]
Six positive pivot tests show that in this basis
$J_6(x)/(53/200)^2+((\phi')^\mathsf T x)^2/(3500/64)^2$ strictly dominates
half the square of each coefficient. Thus every coefficient has magnitude
below two. Of $729$ tuples the only nonzero survivors are
$x=\pm(-11,-7,8,-12,-16,27)$. The transverse and vertical separations exceed
$0.1708/Q$ and $49.28Q^5$. The lower point has transverse radius at least
$0.1708/Q-1/8$, so~\eqref{eq:verticalbound} requires
\[
 49.28Q^5<3496h-3327(0.1708/Q-1/8)^2 .
\]
On each interval cut out by $1,1.01,1.03,1.06$ this fails even with the left
side evaluated at the lower end and the right at the upper.

\paragraph{Overlap for $1.64\le Q\le1.73$.}
The vector $x=(0,1,1,0,-1,0)$ gives a lattice shift $(u,t)$ with
$0.315<Q\|u\|<0.3151$ and $0.999<t/Q^5<1$. Set $d=\|u\|/2$,
so $0.091<d<0.097$ and $t>3$. Write the transverse coordinates
of two points as $w\pm u/2$, and put
\[
 z=w\cdot u/\|u\|,\qquad w_\perp=w-zu/\|u\|,\qquad
 g_\pm=h-\|w\pm u/2\|^2 .
\]
For $g_\pm\ge0$, $\|w\|\le\sqrt{h-d^2}<0.086$, so polarisation gives
\[
 6|m(w+u/2)-m(w-u/2)|\le168\|w\|\|u\|<3 .
\]
Intersect the vertical interval at $w-u/2$ with that at $w+u/2$ shifted down
by $t$. Its length is the positive part of the minimum of the two widths and
the two differences of opposite endpoints. By~\eqref{eq:vertical} it is at
least the positive part of
\[
 \min\{3491g_+,3491g_-,\ 80g_++3411g_--t-3,\
                         3411g_++80g_-+t-3\}.
\]
This remains valid if either $g_\pm<0$. Before taking the positive part the
expression equals
\[
 3491(h-\|w\|^2-d^2)
     -\max\{6982d|z|,\ |t-6662dz|+3\}.
\]
The two terms of the maximum agree at $z_0'=(t+3)/(13644d)$.
Each is $6982d$-Lipschitz, and $|z|\le z_0'+|z-z_0'|$. Hence
the common height is at least
\[
 3491\big(h-\|w_\perp\|^2-(d+z_0'+|z-z_0'|)^2\big)_+ .
\]
Throughout the scale interval
\[
 d+z_0'<\frac{0.3151}{2Q}+\frac{2Q(Q^5+3)}{13644\cdot0.315}
     <0.10742 ,
\]
the last bound by convexity and the two endpoint tests. Integrate
first in the four perpendicular directions, where the unit ball
has volume $\pi^2/2>55v$. The overlap volume divided by $v$ exceeds
\[
 \frac{2\cdot55\cdot3491}{3}
   \int_{0.10742}^{1/8}(1/64-y^2)^3\,dy>0.00004 .
\]
Among $k>0$ hits at most $k-1$ have a successor by this shift, since a highest
point has none. Integrating deducts the entire overlap from the mean, giving
$G_h(Q)<0.0282$ with a uniform strict margin.

\paragraph{Recurrence.}
Taking increasingly separated differences in a convergent subsequence of
powers gives integers $j\to\infty$ with $d_{2^{j/14}}$ tending to the identity
in the compact quotient. For $N=2^j$ the integrand in~\eqref{eq:blockmean}
tends to $G_h(y^{1/14})$. Its argument stays in the packing range, giving the
universal upper bound $K/2^{21}$. Replacing $j$ by $j+10$ places
$(2^{10}y)^{1/14}$ in the overlap range, giving a limiting integral below
$0.0282$. Natural density would force convergence on dyadic intervals. This
proves Theorem~\ref{thm:oscillation}.

\subsection{Increments between two scales}\label{subsec:increments}
Although the distribution of $F_n$ varies between blocks, the two branches
of~\eqref{eq:tent} give a common law for shorter increments. Put
$A(n)=a(n)-\alpha n^2$.

\begin{proposition}[Two-point increment law]\label{prop:increments}
Choose $n$ uniformly in $[N,2N)$ in any odd class modulo twelve. For positive
integers $j=j(N)$ with $N^{1/28}=o(j)$ and $j=o(N^{1/7})$, the quotient
$Y_j(n)=(A(n+12j)-A(n))/j$ converges in distribution to
\[
 \lambda\,\delta_{p_0-1/2}+(1-\lambda)\,\delta_0,\qquad
 \lambda=\frac{1/2-p}{1/2-p_0}.
\]
Here $\delta_c$ denotes unit mass at $c$. The error in the mean of
any $1$-Lipschitz test function is $O(j/N^{1/7}+N^{1/28}/j)$.
\end{proposition}
\begin{proof}
Partition the progression into blocks of $\ce{N^{1/7}}$ terms and extend each
forward by $j$ terms. Only boundedly many projections can be optimal on an
extended block. Indeed the proof of Lemma~\ref{lem:model} bounds their scaled
coordinates. Fixing the scale at the start as in
Proposition~\ref{prop:averaging} leaves vertical motion $O(1)$. The
projections lie in a fixed-radius ball with uniform separation by compactness.
Each stays bounded in these coordinates throughout the block,
so~\eqref{eq:tent} applies with $d=O(N^{1/7})$.

After subtracting $\alpha n^2$, each projection gives the minimum of two
affine functions of the progression index with slopes $p_0-1/2$ and zero
by~\eqref{eq:envelopes}. Since $|d|^{1/4}=O(N^{1/28})$, $A(n)$ lies within
$O(N^{1/28})$ of the upper envelope of these minima. This continuous piecewise
affine function has boundedly many breakpoints. Its difference quotient equals
one of the two slopes except at $O(j)$ starting indices per block and always
lies between them. The mean distance of $Y_j$ to the two slopes is therefore
$O(j/N^{1/7}+N^{1/28}/j)$.

Telescoping gives $\EE Y_j=-12c_*+O(N^{-1/2})$, since the $j$ terms at each
end satisfy $A(n)+c_*n=O(\sqrt N)$ by Theorem~\ref{thm:main}. Now
$-12c_*=p-1/2$. From any $1$-Lipschitz test function subtract the line
interpolating its values at the two slopes. The residual is bounded by twice
the distance to the slopes, while $\EE Y_j$ fixes the mean of the line. This
gives the stated masses and error.
\end{proof}

\section{Reproduction and dependencies}\label{sec:verification}

The companion repository
\url{https://github.com/jasondavies/peaceable-queens-odd} contains the solver
in \texttt{code/} and the finite checks in \texttt{code/checks/}. No files
from the earlier papers are required. The proof of Lemma~\ref{lem:entry}
specifies the stability input from Paper~I. Paper~II supplies the even case of
the eventual aggressor bound.

From the root of the archived checkout run
\texttt{python3 -B code/verify.py verify}. The script checks the SHA-256
manifest, then runs eight chapters sequentially. The Python code uses only the
standard library. All finite comparisons, including root and ellipsoid tests,
use integers, rationals or outward rational intervals. Separate implementation
tests compare counts with literal boards and lattice searches with small
boxes. The replay recomputes the records behind Table~\ref{tab:answers} and
compares the data regenerated by \texttt{figures.py} for
Figures~\ref{fig:switches} and~\ref{fig:peaks} with
\texttt{paper/figures/samples.tex} byte for byte.

The seven Lean files use only Lean~4.37.0 core. The audit
\texttt{lean/proof\_audit.py} treats warnings as errors and runs
\texttt{\#print axioms} on all $274$ declarations, allowing only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Lean
checks algebraic implications between score and error bounds and the threshold
arithmetic, taking external inequalities as hypotheses. For example,
\texttt{Solver.dualInterval} and \texttt{Solver.integerBox} in
\texttt{Solver.lean} prove the scalar steps in the second check of the
records. The matrices and tuple enumeration remain external. The written proof
establishes the correspondence with boards, search correctness and complexity,
the counting and limit arguments and the application of the Subspace Theorem.

\paragraph{Questions.}
How early does the exact program apply? Is the lower limit of the
dyadic proportions in Theorem~\ref{thm:oscillation} computable to
arbitrary precision? What is the distribution of the increments
in Proposition~\ref{prop:increments} for a fixed step?

\paragraph{Acknowledgements.}
The author thanks the contributors to OEIS~A250000 and A308632 for
the computational record and acknowledges S.~Ainley and B.~Jubin
for the construction underlying the switch analysis.

\paragraph{Declaration of AI use.}
The author initiated and directed the research. OpenAI Codex, using
GPT-6.3-Astra, contributed to the mathematical arguments, the design
and implementation of the solver and verification programs, the
Lean proofs, and the drafting and revision of this paper.

\end{document}